\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hyphens]{url}
\usepackage[hidelinks,bookmarksnumbered,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={Plain-Model Quantum Copy-Protection without iO or the QROM for Multi-Point Functions and Hidden-Prefix GGM Pseudorandom Functions with Public-Suffix Puncturing},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={A collision-entropy bound for controlled-Pauli evaluation on public inputs},
  pdfkeywords={quantum copy-protection, learning with errors, hidden-prefix constrained PRFs, public-suffix puncturing, collision entropy}
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{corollary}{Corollary}
\newtheorem*{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newtheorem*{experiment}{Experiment}
\newtheorem*{assumption}{Assumption}
\newsavebox{\schemebox}
\newenvironment{protocol}[1]{%
  \par\medskip\noindent\begin{lrbox}{\schemebox}%
  \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
  \small\setlength{\parskip}{4pt}\textbf{#1}\par\ignorespaces
}{%
  \end{minipage}\end{lrbox}\fbox{\usebox{\schemebox}}\par\medskip
}
\newcommand{\Exp}{\mathsf{Exp}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\hs}{\mathrm{HS}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cat}{\mathbin{\|}}
\newcommand{\trans}{\mathsf{T}}
\newcommand{\hdr}{\mathcal{H}}
\newcommand{\xtree}{\xi_{\mathrm{tree}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\cp}{cp}
\DeclareMathOperator{\Gen}{Gen}
\DeclareMathOperator{\Rea}{Re}

\title{\LARGE\bfseries Plain-Model Quantum Copy-Protection\\
without iO or the QROM for Multi-Point Functions\\
and Hidden-Prefix GGM Pseudorandom Functions\\
with Public-Suffix Puncturing\\[0.55em]
\large\mdseries A collision-entropy bound for controlled-Pauli evaluation on public inputs}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\begingroup
\renewcommand{\thefootnote}{}
\maketitle
\endgroup

\begin{abstract}
We construct plain-model quantum copy-protection schemes for multi-point
functions and hidden-prefix Goldreich--Goldwasser--Micali pseudorandom
functions (PRFs) with public-suffix puncturing. Both support immediate
evaluation without indistinguishability obfuscation or random oracles.

One quantum register suffices for membership in a set of polynomially
many hidden points. Each point recovers the same decoding key from
its own public offset. Under joint and conditional collision bounds
on the points, two separated receivers have joint success probability
at most $1/2+\negl(n)$, even with unbounded computation. This holds
for identical, common-bit, opposite and independent hit-or-fresh
challenges.

Polynomial-modulus learning with errors suffices for adaptive honest
reuse. Under the same assumption and the joint source bound, two
efficient receivers have negligible probability of both recovering
PRF outputs of superlogarithmic length on authorized inputs. For bit
prediction and real-or-random decisions, joint success is at most
$1/2+\negl(n)$ under a conditional input collision bound and prescribed
local laws at each setup.

For the controlled-Pauli carrier, we hold the official evaluator and
classical law fixed. With $s$ inner mixed qubits, a constant score gap
between actual and maximally mixed registers requires a conditional
collision-entropy deficit of at least $2s-O(1)$ bits relative to a
uniform $L$-bit key. The leading coefficient is sharp for this family.
\end{abstract}

\section{Results and security experiments}\label{sec:results}

How can we copy-protect membership in a set of polynomially many hidden
points? Given a list $X=(X_1,\ldots,X_m)$ of distinct $N$-bit strings,
one could try to protect $\ind[x\in\{X_1,\ldots,X_m\}]$ by issuing
a separate point program for each row. A splitter could then send
different programs to different receivers. On hits in different rows,
each receiver might get precisely the program it needs.

We use one quantum register for the entire list. The issuer publishes
one offset per row so that every point recovers the same decoding key
from its own offset. Even on hits in different rows, the two receivers
must answer using shares of a single register.

The same addressing scheme lets us copy-protect a hidden-prefix
pseudorandom function (PRF) with public-suffix puncturing. Here the
register encodes a seed that unmasks the keys for the authorized
subtrees. A query $(x,y)$ consists of a prefix $x$ of length $N$
and a suffix $y$ of length $p$.
\begin{definition}[Hidden prefixes and public-suffix puncturing]
For a privately sampled list $X$ and public lists of deleted suffixes
$D_i\subseteq\bits^p$, the authorized domain is
\[
  \mathcal A_X=\bigcup_{i=1}^m
       \{X_i\}\times(\bits^p\setminus D_i).
\]
The constrained function agrees with the master PRF there and returns
$\bot$ elsewhere. Throughout, \emph{hidden-prefix} refers to this sampled
list, kept private from the splitter. Public-suffix puncturing deletes
leaves only inside these rows. It grants no access to other prefixes.
\end{definition}

A valid input supplies the address, so evaluation requires no release
message or validation service. The authorized domain can be large
even when a uniform ambient query is rarely authorized. For example,
a single prefix with no deleted suffixes admits $2^p$ queries, but
a uniform ambient query is authorized with probability only $2^{-N}$.
Section~\ref{sec:barrier} explains the significance of this distinction
for the proof.

\subsection{Experiments and parameters}

\begin{definition}[Setup and quantifiers]
All lengths, the row count $m\geq 1$ and the total number of holes are
polynomially bounded in the security parameter $n$. A function is
negligible if it is eventually smaller than every inverse polynomial.
Draw $(Z,X)$ first. The public sampling context $Z$ includes the
dimensions and, for public-suffix puncturing, the lists $(D_i)_i$.
Evaluate the source conditions at this context. Only then sample the
master seed (when used), the independent public generator matrices
and the other issuance coins, all fresh at the specified dimensions.
Given $Z$, the strategy's initial auxiliary system is independent of
the private setup and issuance coins.

Statistical bounds hold in arbitrary finite dimensions. In computational
statements the strategy, auxiliary state preparation, setup and joint
question sampler are uniform quantum polynomial time (QPT). Negligible
terms may depend on these fixed algorithms. Charge statistical sampling
errors by distance to the specified laws, summed over polynomially many
calls. We allow a negligible total cost.
\end{definition}

\begin{definition}[Joint score for one issuance]
A splitter gets the entire program, including its public headers. It
applies a quantum channel with two outputs. After separation, each
receiver gets its own classical question and produces an answer without
communication. Entanglement and arbitrary local processing are allowed.
The \emph{joint score} is $\Pr[\Exp=1]$, the unconditional probability
that both answers are correct. A missing or malformed answer loses the
trial. A prescribed rejection $\bot$ is a valid answer. There is no
postselection, return test or separate oracle for authorized evaluations
before separation. The strategy may use the program locally as often as
its time bound permits. The sampler shares no secret state with it.
\end{definition}

Aborts contribute zero. We keep the accepting state subnormalized
throughout. Completing a measurement by assigning every missing or
malformed output a valid answer can only increase the joint score.

We need to extract the row hashes jointly and to control how much
the public offsets change the marginal law of one row. Conditions A
and B in Section~\ref{sec:records} give these guarantees. For a uniform
list sampled without replacement, both hold whenever
\begin{equation}\label{eq:entropy}
  \log_2(2^N-m+1)\ \geq\ h+L+2n,
\end{equation}
where $h,L$ are the two address lengths for the chosen construction.
For an unordered uniform set, the issuer can choose the ordering
uniformly. Issuance requires only the list itself. Conditional sampling
on hash preimages enters solely in the proof.

\begin{experiment}[$\Exp_{\mathrm{mem}}$]
Issue the membership program of Section~\ref{sec:encoding} and split it.
At fixed $Z$ choose the row pair from one joint law independent of
$X$, issuance and the branch coins. The pair may be fixed. The identical
game uses the same row twice. The referee may reveal the indices at
question time. A hit in row $i$ is $X_i$. A fresh question in
that row is an independent draw from its marginal law at the given
public context. The referee always scores actual membership, including
accidental hits.
\begin{enumerate}
\item In the identical game both receivers get the same question,
chosen by a fair coin between a hit and a fresh draw.
\item In the common-bit game both get hits or both get independent
fresh draws, with equal probability.
\item In the opposite game one gets a hit and the other a fresh draw,
in a uniformly random orientation.
\item In the independent game each has a separate fair hit-or-fresh
coin and separate fresh randomness.
\end{enumerate}
For public compute-and-compare, the row value is a circuit output.
Sample a preimage from a fixed kernel given the row, output and $Z$,
supported on that fiber. Use this same kernel on hits and fresh draws.
An appended allowed suffix follows the same rule given the row, prefix
and $Z$. Share the entire question in the identical game. In other
games use independent local kernel coins for independent alternatives,
including a fresh draw paired with a hit. In those games two hits may
use a joint kernel on the issued list with the specified local laws. Public coins
fixed independently before the branch may be conditioned on throughout
if all these laws still hold.
\end{experiment}

\begin{theorem}[Multi-point membership]\label{thm:membership}
Under A and B, each of the four laws of $\Exp_{\mathrm{mem}}$ has
statistical joint score at most $1/2+\negl(n)$. The same bound holds
for public compute-and-compare with the stated preimage kernels and
source conditions on the output list.
\end{theorem}

A query carries no row label. Two hits in the same row give the same
$X_i$. For a uniform set, independent uniform row choices yield
conditionally independent uniform members on hits and uniform ambient
inputs on fresh draws. Theorem~\ref{thm:membership} holds without
computational assumptions. Adaptive honest reuse after the caller
sees the headers relies on decisional learning with errors (LWE),
as shown in Section~\ref{sec:reuse}.

For the hidden-prefix PRF with public-suffix puncturing, the two classical
tests concern the unrestricted master function and a single
disclosed constrained key, respectively. The quantum experiment asks
whether a splitter given one program can enable both receivers to
answer authorized questions after separation.

\begin{experiment}[Classical queries and one constrained key]
In $\Exp_{\mathrm{master}}$, a QPT test with the public parameters
makes polynomially many adaptive classical queries to either the master
PRF or a consistent uniform random function on $\bits^{N+p}$.
It receives no constrained key.

In $\Exp_{\mathrm{sel}}$, fix one policy $(X,(D_i)_i)$ and a polynomial
list of distinct inputs outside $\mathcal A_X$ before sampling the
independent master seed and generator matrices. The list can depend on
$(Z,X)$. Give the test the public parameters, full policy, one classical
constrained key, the forbidden list and either the vector of true
values on that list or independent uniform $b$-bit words.
There is no further oracle. In both comparisons
the advantage is the absolute difference of acceptance probabilities.
\end{experiment}

\begin{experiment}[Authorized questions after the split]
Require $\mathcal A_X\ne\varnothing$. Issue one hidden-prefix credential
with public-suffix puncturing. After separation sample the two authorized
inputs and visible policy data jointly from $(X,Z)$ with fresh coins.
This input law is independent of the remaining setup given $(X,Z)$.
The inputs may coincide. For receiver $i$, write $x$ for a full input
(including the suffix), $d'$ for the visible data, possibly including
$X$, and $\Lambda_i(x,d'\mid X,Z)$ for their marginal mass.

In $\Exp_{\mathrm{word}}$ the target is the entire authorized value
$f(x)$. In $\Exp_{\mathrm{bit}}$ it is $f(x)$ for $b=1$. Neither
experiment supplies other labels. In $\Exp_{\mathrm{dec}}$ the receiver
also sees a candidate $c$ and must guess a sign $a$, with $+1$ for real.
Fix the full classical setup record $\omega$ \emph{before} sampling
either question, including $Z,X$, the headers, the private coins and
the current function $f$. Write $p_i^\omega(x,d',a,c)$ for the local
joint mass conditional on this record. At every such record require
\[
 \begin{aligned}
 p_i^\omega(x,d',+1,c)&=\tfrac12\Lambda_i(x,d'\mid X,Z)\ind[c=f(x)],\\
 p_i^\omega(x,d',-1,c)&=\tfrac12\Lambda_i(x,d'\mid X,Z)2^{-b}.
 \end{aligned}
\]
Score the sign even when a random word equals $f(x)$. A coin may
correlate with the other question. Identical questions with a common
coin and independent questions with independent coins are both allowed.

The joint sampler uses only $(X,Z)$ and, for candidates, classical
authorized evaluations. It must preserve the specified laws for every
authorized oracle $f:\mathcal A_X\to\bits^b$, including each replacement
in the proof. Marginals must be independently
repeatable with fresh randomness at fixed classical inputs and oracle.
Projecting fresh runs of the joint sampler suffices. These sampling
rights belong to the referee alone.
\end{experiment}

\begin{theorem}[Hidden-prefix GGM with public-suffix puncturing]\label{thm:prf}
Assume A and the polynomial-modulus LWE assumption of
Section~\ref{sec:encoding}. The master PRF has input length $N+p$ and
output length $b\geq 1$. Under the setup order and experiments above,
the construction in Section~\ref{sec:tree} has the following guarantees.
\begin{enumerate}
\item The advantages in $\Exp_{\mathrm{master}}$ and
$\Exp_{\mathrm{sel}}$ are negligible. The latter includes selectively
chosen deleted suffixes within a row.
\item For $b=\omega(\log n)$ the joint score in $\Exp_{\mathrm{word}}$
is negligible. The two rows can differ and the suffixes can be fixed.
\item Suppose each authorized input marginal has negligible expected
collision probability conditional on $(X,Z)$. The joint score is at
most $1/2+\negl(n)$ in $\Exp_{\mathrm{bit}}$ for $b=1$ and in
$\Exp_{\mathrm{dec}}$ for every $b$.
\item On a polynomial-size authorized domain, a separate table
construction gives the $\Exp_{\mathrm{bit}}$ bound without the
collision condition. This includes $m$ hidden isolated points.
\end{enumerate}
\end{theorem}

In fact item~1 needs only the setup order, efficient sampling and LWE.
Condition A first enters in items~2--4. In item~3 sum out visible data
and candidates before computing collisions of the full input. Uniform
sampling on $\mathcal A_X$ gives $1/|\mathcal A_X|$, negligible for
$p=\omega(\log n)$ with polynomially many deletions. Even one fixed
row suffices with a uniform allowed suffix in this regime.

The selective experiment in item~1 discloses the policy along with
the constrained key. In items~2--4 the prefixes remain hidden until
separation. The theorem gives no adaptive constrained-key oracle,
general policy privacy or security against superposition queries to
the PRF. Neither construction uses indistinguishability obfuscation
(iO) or the quantum random oracle model (QROM).

\begin{corollary}[One credential for both tasks]
With the enlarged register of Section~\ref{sec:shared}, A and B for the
new lengths, and the same LWE assumption, one issuance supports both
prefix membership and hidden-prefix PRF evaluation with public-suffix
puncturing in separate experiments.
The membership bound for this shared credential is \emph{computational}.
It includes a tree comparison gap $\xtree$ in addition to the statistical
bound of Theorem~\ref{thm:membership}. This also covers a hit-or-fresh
test requiring the full PRF word on a hit, using rows with an allowed
suffix and the suffix kernels of $\Exp_{\mathrm{mem}}$.
\end{corollary}

\subsection{Technical overview}

Peng and Wu~\cite{PW27} give the single-point construction, covariance
estimate, binary comparison, nested subspaces and finite generator.
Their encryption work~\cite{PW26} gives the inner encoding and a
weighted estimate for coupled decisions. We prove the estimates used
here, treating correlated rows and different question marginals.

\paragraph{One key for many points.}
Each offset is uniform in isolation. Together the offsets reveal
the pairwise XORs of the hashes, since the same key masks every
row. We therefore extract the hashes jointly. In the ideal experiment
we can fix the public headers, choose a uniform key and sample the
entire list conditional on its hashes. Two hits come from this one
list even when the rows differ.

For a fresh draw we keep one row and extract all other hashes given
that row. This lets us substitute a new independent record at the
same headers. Identical questions share that record and reduce to
a binary comparison at one key. For the common-bit law, only the fresh
term factors. Short products between two exceptional subspaces then
control the Schur complement of the remaining space.

\paragraph{A seed in the quantum register.}
For hidden-prefix GGM with public-suffix puncturing, the issuer
publishes a masked collection of subtree seeds. The register encodes the
seed that generates the mask. A direct pseudorandomness argument for
the mask would have to prepare a quantum encoding of the unknown
generator seed. We first sample independent uniform subtree seeds and
use the same replacements in the header and for all authorized answers.
The masked collection is then uniform even at a fixed generator seed.

At fixed headers and encoded word we bound joint success by two
local means on a maximally mixed input. Only in those means can we
replace the pad without preparing the encoding of an unknown seed.

For long words we average the product of the two correct-answer
effects over the actual coupled questions. For bits and decisions the
means need not be small. To preserve the one-half baseline we instead
test signed averages using fresh labels, allowing different marginals
and candidates that depend on the hidden function.

Table~\ref{tab:costs} separates the statistical bounds in
Sections~\ref{sec:reference}--\ref{sec:independent} from the tree and
local comparisons in Sections~\ref{sec:tree}--\ref{sec:scores}.

\begin{table}[tbp]
\centering\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.15}
\caption{Hybrid order and error bounds by experiment. Statistical
costs are averaged over the public context. Each $\xi$ bounds an
averaged computational gap for the indicated test.}
\label{tab:costs}
\begin{tabular}{@{}p{.195\linewidth}p{.47\linewidth}p{.29\linewidth}@{}}
\toprule
Experiment & Comparison in proof order & Cost or bound \\
\midrule
Honest reuse & Replace reads along the ideal history, then bound
modular collisions (Section~\ref{sec:reuse}). &
$2Qm\sqrt{2\delta}$ plus collision probability \\
Membership & Charge accidental hits, change issuance, then replace
at most two fresh draws. Use \eqref{eq:pair} or the indicator bounds. &
$\tfrac12+\varepsilon+e_{\rm rec}$ \\
Classical PRF & Replace streams in order. Cache first visits for
master queries. Restore the authorized frontier in the selective test. &
LWE gap plus $\nu$ per stream step \\
Forest joint score & Replace the frontier in header and scoring,
write $R=C\oplus\Gen_B(v)$ with uniform $C$, then idealize addresses. &
$\xtree+\Delta$ once \\
Word mean $i$ & On $I/d$ restore addresses, replace pad, then one
label. Apply \eqref{eq:means} to the coupled pair. &
$2^{-b}+\Delta+\xi_{\rm pad}+\xi_{\rm leaf}$ \\
Signed mean $i$ & On $I/d$ restore addresses, replace pad, then
all requested labels. Count repeats involving a final input. &
$\Delta+\xi_i+(2j_{\max}+1)c_i$ \\
Boolean table & Replace bits also in scoring, idealize addresses,
then use \eqref{eq:pair}. &
\eqref{eq:pair} plus tree gap and $\Delta$ \\
Shared membership & Replace frontier before the membership argument
at the enlarged lengths. &
$\tfrac12+\varepsilon+e_{\rm rec}+\xtree$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Encoding, parameters and honest evaluation}\label{sec:encoding}

For $n\geq16$ all four programs use
\[
\begin{aligned}
 w&=\lceil\log_2\max(n,N)\rceil,& a&=12w,& q&=2^a,& h&=na,\\
 \kappa&=(20w+10)n,& \delta&=2^{-n},& J&=512n+1,\\
 r&=h+t-1,& L&=2st+t(t+1)/2,& \ell&=h+L.
\end{aligned}
\]
Choose $t$ first, then $r,s$ and finally $L,\ell$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Program & $t$ & $s$\\
\midrule
Membership & $n$ & $r+10n+J(t+5n+8)$\\
Masked GGM forest & $n+\kappa$ & $r+10n$\\
Tabulated Boolean function & $n+1$ & $r+10n$\\
Shared credential & $n+\kappa$ & $r+10n+J(t+5n+8)$\\
\bottomrule
\end{tabular}
\end{center}
For fixed $n,N$ the qubit count $t+s+r$ is independent of the row count,
number of deletions and free suffix length. The headers grow with the policy.
For polynomial $N$, the right side of \eqref{eq:entropy} is $O(n^3)$
for membership, $O(n^2\log^2 n)$ for the masked forest and
$O(n^3\log^2 n)$ for the shared credential. Thus $N=n^4$ suffices
asymptotically for polynomial $m$, although the constants are large.

\begin{assumption}[Decisional LWE]
Let $M$ be a uniform matrix over $\mathbb Z_q$ with $n$ columns and
$\max(N,4n)$ rows. Let $\lambda$ be a uniform independent vector in
$\mathbb Z_q^n$. Draw independent integer errors with probabilities
proportional to $\exp(-j^2/(2n^2))$ at $j\in\mathbb Z$. We assume that
the classical distributions
\[
   (M,M\lambda+e\bmod q)
       \quad\text{and}\quad (M,U)
\]
are computationally indistinguishable to QPT tests, where $U$ is a
uniform independent vector of the appropriate length. We use the
decisional LWE formulation~\cite{Reg09} at these parameters as an
assumption. Shorter matrices follow by projection. Both the modulus
and its ratio to the noise scale are polynomial. Reductions sample all
other independent public matrices directly.
\end{assumption}

\subsection{A mixed controlled-Pauli register}

The register has two mixed suffixes. The phase and the first suffix
implement the controlled-Pauli encoding of Peng and Wu~\cite{PW26}.
The second suffix carries the shift used to verify an address
as in~\cite{PW27}.

The encoding uses binary vectors with addition denoted by $+$ or
$\oplus$. For $v,w\in\F^s$ the Pauli operator acts by
$W(v,w)\ket{d_0}=(-1)^{w\cdot d_0}\ket{d_0+v}$.
For $z\in\F^h$, the vector $T_z y\in\F^r$ lists the coefficients
of the ordinary polynomial product of $z$ and $y\in\F^t$ in increasing
order of degree over $\F$. If $z\ne z'$, then $T_z+T_{z'}$ is injective
since the product of nonzero polynomials has nonzero leading coefficient.

An $L$-bit key $k=(A,B,f)$ consists of two binary $s$-by-$t$ matrices
and the linear and square-free quadratic coefficients of a polynomial
$f$ with zero constant term. We encode a word $u\in\F^t$ by
\begin{equation}\label{eq:carrier}
\begin{aligned}
 V(k,z,u)\psi
  &=2^{-t/2}\sum_{y\in\F^t}(-1)^{f(y)+u\cdot y}\ket{y}
       \otimes\bigl(W(Ay,By)\otimes W(T_z y,0)\bigr)\psi,\\
 \rho(k,z,u)&=2^{-s-r}V(k,z,u)V(k,z,u)^\dagger,
       \qquad d=2^{t+s+r}.
\end{aligned}
\end{equation}
The map $V$ is an isometry. The issuer applies the Walsh transform to
$\ket{u}$, followed by the phase for $f$ and the controlled signs and
shifts on a maximally mixed suffix. We denote the resulting unitary on
all three registers by $D(k,z)$. The issuer can prepare the suffix by
discarding halves of EPR pairs and supplies no purification.

We use two distinct averages. At fixed $k,z$ the word subspaces are
orthogonal and complete, so $\E_u\rho=I/d$ for uniform $u$. This
realizes the mixed alternative at a specified key. At fixed $z,u$,
$\E_k\rho=I/d$ for uniform $k$ because the linear phase cancels each
off-diagonal prefix block. This centers the channel reference.

\subsection{Addressing all rows with one key}

Independently for each row $j$, the issuer samples a uniform
$N$-by-$n$ matrix $M_j$ over $\mathbb Z_q$ and an independent uniform
binary affine map $H^{\rm addr}_j:\F^N\to\F^L$, including a random constant.
These choices define the public maps
\[
 F_j(x)=\operatorname{bin}_a(M_j^{\trans} x\bmod q),
 \qquad G_j(x)=F_j(x)\cat H^{\rm addr}_j(x),
\]
where $\operatorname{bin}_a$ concatenates the $a$-bit representatives
of the entries and $\cat$ denotes concatenation. For distinct fixed
$x,x'$ a coordinate of the integer difference is $\pm1$, a unit
modulo $q$. Thus $F_j$ collides with probability $2^{-h}$. Independently
$H^{\rm addr}_j$ collides with probability $2^{-L}$. The collision probability of
$G_j$ is exactly $2^{-\ell}$. This uses only pairwise collision
probabilities~\cite{CW79} and allows $F_j(0)=0$.

\begin{protocol}{Scheme 1. Shared addressing and membership}
\emph{Issue.} Sample the maps above and choose a single uniform
$K=z\cat k$ independently of everything else.
Publish the maps $G=(G_j)_j$ and the offsets
\begin{equation}\label{eq:offsets}
   a_j=K\oplus G_j(X_j),\qquad 1\leq j\leq m.
\end{equation}
Issue one copy of \eqref{eq:carrier}. For membership $u=0^n$. For the
other programs append a secret payload to $0^n$.

\emph{Read.} To read row $j$ at
$x$, parse $a_j\oplus G_j(x)$ as a candidate pair $(z',k')$, apply
$D(k',z')^\dagger$ and test the first $n$ bits for zero. Keep a single
failure symbol on rejection and the requisite payload on acceptance.
Compute, copy the row result and undo the computation coherently.

\emph{Evaluate.} Read the rows in a fixed order. Membership returns
their logical OR. For the hidden-prefix PRF with public-suffix puncturing
use the first passing row and check the suffix policy,
returning $\bot$ if no row passes or the suffix is forbidden. Copy the
final output to a clean register and reverse the work.
\end{protocol}

\subsection{Correctness and adaptive honest reuse}\label{sec:reuse}

\begin{experiment}[$\Exp_{\mathrm{reuse}}$]
An efficient caller can see the headers, list and secret and choose
polynomially many classical queries adaptively from its transcript.
Only the official evaluator operates on the program. The caller
leaves the register intact between calls.
Compare the final transcript and restored program with the ideal
process returning exact function values and leaving the state intact.
\end{experiment}

On an intact register, a read of row $i$ at $X_i$ recovers the entire
word with certainty. If $F_i(x)\ne F_i(X_i)$, each decoded word has
probability $2^{-t}$. Indeed, for the candidate isometry $V'$ of a
given word, this probability is $2^{-s-r}\norm{{V'}^\dagger V}_{\hs}^2$,
where $\norm{A}_{\hs}^2=\tr(A^\dagger A)$. The product ${V'}^\dagger V$
is $2^{-t}$ times a sum of $2^t$ signed unitaries. Their shifts on
the second suffix are pairwise distinct by injectivity of
$T_z+T_{z'}$, so all Hilbert--Schmidt cross terms vanish. Summing over
words beginning with $0^n$ gives false acceptance probability $2^{-n}$.

If a row read has error probability $e$ on the intact state, the
actual and ideal compute-copy-undo reads on a purification have inner
product $1-e$ and hence vector distance $\sqrt{2e}$. We replace real
reads by ideal ones in order. With an ideal prefix and a real suffix,
each replacement incurs only the distance for an intact input. By
the unitary triangle inequality, computing and copying the final
answer and undoing the reads doubles the sum of these distances.
The argument requires no independence between successive measurements.

For $Q$ calls such that, conditional on the context, the list and the
ideal query history are jointly independent of the address maps,
the trace distance including restoration is at most
\[
      2Qm\sqrt{2\cdot2^{-n}}+Qm\,2^{-h}.
\]
The second term bounds any modular collision on distinct inputs in
that history. This includes adaptive queries based on private coins
and ideal answers. For a caller seeing headers, use instead the
collision probability along its own ideal history, simulated with
exact answers and no outcomes from imperfect reads.

For an efficient caller, we bound this probability by a reduction to
decisional LWE. The reduction embeds the LWE matrix in one row, keeps
the challenge vector private and simulates the remaining headers and
ideal answers from the known list and secret. If the history yields a
verified collision between distinct inputs in that row, the reduction
forms their integer difference $d'$. It tests whether the centered
inner product of this difference with the challenge vector has
absolute value at most $Nn^2$. In the structured distribution the
matrix term vanishes. A geometric sum bounds the tail beyond $n^2$
for each error coordinate by $4\exp(-n^2/2)$. For a uniform
challenge vector, the inner product is uniform because the difference
has a unit coordinate and the history did not use the vector. For
row collision probability $\pi$ and distinguishing gap
$\xi_{\mathrm{LWE}}$ we obtain
\[
 \pi\left(1-\frac{2Nn^2+1}{q}\right)
       \leq \xi_{\mathrm{LWE}}+4N\exp(-n^2/2).
\]
Since $2(2Nn^2+1)\leq6\max(n,N)^3\leq q$, the factor on the left
is at least $1/2$. Choosing the row uniformly
loses at most a factor $m$ in bounding the probability of a collision
in any row. Thus the error is negligible for polynomially many honest
uses in the stated experiment. This guarantee concerns the caller's
queries and does not imply simultaneous correctness on all inputs
for a fixed hash description.

\section{Joint extraction and the distribution of a hit}\label{sec:records}

Replacing the issued list and key will cost $\Delta$. Each independent
fresh record for row $j$ will cost at most $\Delta+\Delta_j$ more.
We first quantify these costs for correlated rows.

Fix the dimensions. Write $[m]=\{1,\ldots,m\}$ and $R=2^\ell$.
For classical side information $Z$ put
$\cp(Y\mid Z)=\E_Z\sum_y\Pr[Y=y\mid Z]^2$.
The maps are independent of the source and side information.
For any row set $I$ define
\begin{equation}\label{eq:extraction}
 \Delta(I\mid Z)=\frac{1}{2}\sqrt{
  \sum_{\varnothing\ne S\subseteq I}(R-1)^{|S|}
                       \cp(X_S\mid Z)} .
\end{equation}
At public context $Z=z_0$ let $\Delta_{z_0}$ be this expression for
$[m]$ in the conditional law, and $\Delta_{j,z_0}$ the expression for
$[m]\setminus\{j\}$ with $X_j$ as side information in that law.
Thus we average collisions over $X_j$ inside the root. Suppress $z_0$
in pointwise formulas, write $\mu_j$ for the row marginal, and let
$c_0$ be the largest probability over $j$ that a fresh independent
draw from $\mu_j$ belongs to the issued list.

\begin{definition}[Source conditions]
\textbf{A.} $\E_Z\Delta_Z$ is negligible.
\quad\textbf{B.} $\E_Z\max_j\Delta_{j,Z}$ is negligible.
\end{definition}
Uniform bounds suffice. At fixed dimensions, taking the square root
after averaging collisions over contexts gives a sufficient upper
bound by Jensen. Keep the row maximum inside the context average
or bound it by the sum over polynomially many rows. All subsequent
statistical costs are averaged over contexts, including any maxima.

Condition A already controls accidents. Each singleton in
\eqref{eq:extraction} gives $(R-1)\|\mu_j\|_2^2\leq4\Delta^2$.
A union bound and Cauchy--Schwarz give
\[
 c_0\leq\min\{1,\max_j\sum_l\ip{\mu_j}{\mu_l}\}
 \leq\min\{1,4m\Delta^2/(R-1)\}
 \leq 2\sqrt{m/(R-1)}\,\Delta .
\]
The last step uses $\min(1,x^2)\leq x$ for $x\geq0$ and survives
averaging. We keep the actual cost $2c_0$ in the finite bounds.

As in distributed leftover hashing~\cite[Lemma~3 and Appendix~C]{Chou},
subsets index the error. Exact pairwise collision probabilities give
an identity before passage to total variation.

\begin{lemma}[Exact collision expansion and joint extraction]
Let $P_{Z,G}$ denote the conditional mass function of
$(G_i(X_i))_{i\in I}$ given $Z,G$, and $U_I$ the uniform law on its
$R^{|I|}$ cells. Then
\[
 R^{|I|}\E_{Z,G}\sum_g\bigl(P_{Z,G}(g)-U_I(g)\bigr)^2
 =\sum_{\varnothing\ne S\subseteq I}(R-1)^{|S|}\cp(X_S\mid Z).
\]
The total variation distance between
$(Z,G,(G_i(X_i))_{i\in I})$ and the same side information and maps
with independent uniform outputs is at most $\Delta(I\mid Z)$.
\end{lemma}
\begin{proof}
Draw independent copies $X,X'$ conditional on $Z$. For these two lists,
the probability over the maps that all the indicated hashes agree is
\[
    R^{-|I|}\prod_{i\in I}
         \left(1+(R-1)\ind[X_i=X'_i]\right).
\]
Average and expand. The empty term is $R^{-|I|}$. Subtracting it
from the collision probability gives the expected squared Euclidean
distance of the conditional output law given $Z,G$ from uniform.
Cauchy--Schwarz on the $R^{|I|}$ cells and Jensen's inequality give
\eqref{eq:extraction}, including the factor $1/2$ for total variation.
\end{proof}

If all collision terms in an applicable sum are at most $2^{-k_0|S|}$
with $k_0\geq\ell+2n$, then
\[
 \Delta(I\mid Z)\leq \tfrac{1}{2}\sqrt{(1+2^{-2n})^{|I|}-1}.
\]
Under uniform sampling without replacement, any projection, even after
fixing one other row, is uniform on ordered distinct strings from the
remaining universe. Its collision probability is at most
$(2^N-m+1)^{-|S|}$, proving the sufficiency of \eqref{eq:entropy}.
Independent draws of min-entropy at least $k_0$ also work when
conditioned to be distinct. The probability of a repetition before
conditioning is at most $\binom m2 2^{-k_0}$. After fixing any supported
single row, the same union bound applies, since every other row hits
its value with probability at most $2^{-k_0}$. Each projected atom
increases by at most the reciprocal of the corresponding distinctness
probability. Thus the collision estimates remain negligible after
conditioning.

\subsection{The conditional record}

At fixed $Z$ write $Q_G(\cdot\mid g)$ for the true conditional list
law given the hashes, extended on empty fibers by any supported list.
The ideal law draws $K$ and the offsets $\mathbf a$ independently
uniformly, then uses $Q_G$ at $g_j=K\oplus a_j$. The bijection
$(K,g)\leftrightarrow(K,\mathbf a)$ and joint extraction cost $\Delta$.
Appending the same kernel and all subsequent systems preserves this
bound in trace distance. At fixed ideal headers $G,\mathbf a$, $K$
is uniform.

Write $\omega$ for the setup before questions, including this key and
list. Appending the actual draws gives $\widehat\omega$. Both hits use
one list. Let $\nu_j$ be the law of $X_j$ in a new independent ideal
setup at the same headers. Then
\begin{equation}\label{eq:fresh}
  \E_{G,\mathbf a}\TV(\nu_j,\mu_j)\leq\Delta+\Delta_j .
\end{equation}
Indeed, first return $(G,\mathbf a,X_j)$ to the true law at cost
$\Delta$. Keep $X_j$ and its hash and extract all other hashes given
$X_j$ at cost $\Delta_j$. The uniform key makes $a_j$ uniform given
$G,X_j$, and the other offsets are uniform even given $G,K,X_j$.
The endpoints have the same header marginal, proving \eqref{eq:fresh}.

\paragraph{Why condition on one row?}
For uniform $x\in\bits^N$ and fixed $a\ne0$, $(x,x\oplus a)$ has
uniform marginals and unordered entropy $N-1$. Given the first row
and maps, the second hash is deterministic, at distance $1-2^{-\ell}$
from uniform. Even A holds for $N\geq2\ell+2n$ since
$4\Delta^2=(R^2-1)2^{-N}$. Thus B adds information. This is a
limitation of the comparison in \eqref{eq:fresh}. Mapping each
orbit to its smaller member reduces this membership problem to one target.

\paragraph{Cost in the games.}
Fix the branch-independent row pair and permitted public coins in
$\Exp_{\mathrm{mem}}$. In the true game score fresh draws as misses
at cost at most $2c_0$. Change the issued setup at cost $\Delta$,
leaving each fresh draw independent with its original law $\mu_j$.
Use \eqref{eq:fresh} once per new record, sharing the entire draw in
the identical game and using independent records and kernel coins on
independent alternatives. The total cost is at most
\begin{equation}\label{eq:records}
  e_{\mathrm{rec}}=3\Delta+2\max_j\Delta_j+2c_0 .
\end{equation}
Authorized PRF inputs need only the issued comparison. No efficient
reduction samples from $Q_G$.

\section{Estimates on a shared channel reference}\label{sec:reference}

Fix the public headers, including $Z$. Let $\Phi^*$ be the unital
completely positive map pulling joint effects back through the splitter
to the $d$-dimensional input. Only the reference and carrier need matrix
units. The two local algebras may be commuting von Neumann algebras,
including tracial or type~III algebras. We use no trace on them.
An effect lies between $0$ and $I$. Unsubscripted norms are operator norms.
Include abort flags in the channel so each success effect vanishes on
the corresponding failure branch.

With $\chi=d^{-1/2}\sum_j\ket{j}\ket{j}$, define the normalized Choi
state by $\Omega(A)=\ip{\chi}{(\mathrm{id}\otimes\Phi^*)(A)\chi}$.
Expanding the sum gives the score of every output effect $B$,
\begin{equation}\label{eq:choi}
  \Phi(\rho)(B)=\tr(\rho\,\Phi^*(B))
       =\Omega(d\rho^{\trans}\otimes B).
\end{equation}
We can represent a state by a unit vector using left multiplication
on the completion of the algebra modulo null vectors for
$\ip{A}{B}=\Omega(A^\dagger B)$. The class of $I$ represents $\Omega$,
and left multiplication by $T$ is bounded since
$A^\dagger T^\dagger TA\leq\norm{T}^2 A^\dagger A$.

Let $\theta$ denote the fixed data, including the headers and usually
$z,u$. In the setup $\omega$ assume $k$ uniform given these data and
$z,u$. Set $R_\omega=d\rho(k,z,u)^{\trans}$ and $F_\omega=R_\omega-I$.
Then $\E[R_\omega\mid\theta]=I$ and $\norm{R_\omega}=2^t$.
The record $\widehat\omega$ may append arbitrary dependent draws to
$\omega$ \emph{inside} the expectation. We never require uniformity
of $k$ after conditioning on those draws.

\subsection{Covariance of the register}

For any complex coefficients $c_{ij}$,
\begin{equation}\label{eq:covariance}
  \E_k\abs{\sum_{i,j}(F_\omega)_{ij}c_{ij}}^2
       \leq \beta\sum_{i,j}|c_{ij}|^2,\qquad
       \beta=2^{1+r-s}.
\end{equation}
We first work at fixed $z,u$ and omit the second mixed suffix.
Centering makes the diagonal prefix blocks vanish. For unequal
prefixes $y,y'$, we write $a=y+y'$. The entry at suffix indices
$p,p'$ vanishes unless $p+p'=Aa$. When this equality holds, the
exponent of its sign is
\[
         f(y)+f(y')+u\cdot a+(Ba)\cdot(p+Ay).
\]
In the covariance calculation, averaging over the linear phase forces
both prefix differences to equal $a$. The other prefix pair
thus has the form $y+v,y'+v$. Averaging over the quadratic coefficients
forces $v_i a_j+v_j a_i=0$ for every $i<j$. A nonzero coordinate of
$a$ then gives $v=0$ or $a$. By real symmetry we may orient the two
pairs alike. Conditional on $A$, the uniform $Ba$ forces the same $p$ and
hence the same $p'$. Each nonzero variance is $2^{-s}$, the probability
of the shift constraint. The two orientations form a covariance block
of norm $2^{1-s}$. Tensoring with an identity on $r$ qubits costs at
most $2^r$ in squared norm by Cauchy--Schwarz on its diagonal. The
controlled shift for fixed $z$ conjugates by a fixed unitary, and
transpose also preserves the Hilbert--Schmidt norm. This proves
\eqref{eq:covariance}.

\subsection{Products involving different receivers}

For local effects $B=B(\widehat\omega)$ and $C=C(\widehat\omega)$
in the two respective algebras, take every expectation over the same
$\widehat\omega$ given $\theta$. Suppress identities on unused factors.
\begin{equation}\label{eq:effects}
\begin{aligned}
 D&=\E B, & E&=\E C,\\
 S&=\E R_\omega B=D+U, & T&=\E R_\omega C=E+V,\\
 W&=\E R_\omega BC .
\end{aligned}
\end{equation}
Pointwise commutation gives $0\leq W\leq S,T\leq I$ and, by expanding
$(I-B)(I-C)$, $W\geq S+T-I$. Also $U$ commutes with $E$ and $V$
with $D$. The operators $S,T$ share the reference and need not commute.

Using reference indices for blocks, \eqref{eq:covariance} implies
\begin{equation}\label{eq:rows}
  \sum_{i,j}U_{ij}^\dagger U_{ij}\leq\beta I,\qquad
  \sum_{j,l}V_{jl}V_{jl}^\dagger\leq\beta I
\end{equation}
and the bounds with receivers exchanged. Indeed, the coefficient map
in \eqref{eq:covariance} into $L^2$ has norm at most $\sqrt{\beta}$,
also after appending draws or averaging over $z,u$. Apply the adjoint
of its complex conjugate componentwise to $B\xi$ to bound the sum of
squared norms by $\beta\E\norm{B\xi}^2$. Hermiticity gives the row bound.

\paragraph{Insertion between local blocks.}
We prove the conditional-overlap estimate of~\cite[Sec.~4.2]{ARS26}
and~\cite[Appendix~A, Lemma~6]{BBC26} with an intervening operator.
For a specified decomposition $Y=\sum_l A_l\otimes B_l C_l$ into
reference and two local factors, put
$\mathcal C(Y)=\sum_l\norm{A_l}\norm{B_l}\norm{C_l}$.
Allow absolutely convergent sums. Expanding in order makes the cost
of a product at most the product of the costs. With constants $b_1,b_2$
for the two Hermitian block operators $U,V$ in \eqref{eq:rows},
\begin{equation}\label{eq:insert}
 \max\{\norm{UYV},\norm{VYU}\}\leq\sqrt{b_1b_2}\,\mathcal C(Y).
\end{equation}
Indeed the matrix element of $UV$ on unit block columns $\xi,\zeta$
is $\sum_{i,j,l}\ip{V_{jl}^\dagger\xi_i}{U_{ij}\zeta_l}$ by local
commutation. Cauchy--Schwarz over all three indices gives
$\sqrt{b_1b_2}$. A reference insertion acts on the middle index with
its operator norm. Move $C_l$ to the left and $B_l$ to the right
before applying this bound, then sum. Taking adjoints gives the reverse
order. Here $b_1=b_2=\beta$. The binary test uses $d_0/M$ instead.

\subsection{Two mean scores suffice}\label{sec:means}

\begin{lemma}[Two mean scores]
For \eqref{eq:effects} at fixed $\theta$ put
$e_1(\theta)=\Omega(D)$ and $e_2(\theta)=\Omega(E)$.
For any coupling of the appended draws and $0<\alpha\leq1$,
\begin{equation}\label{eq:means}
 \Omega(W)\leq\sqrt{\beta+2\alpha+\alpha^2}
       +2\sqrt{\frac{e_1(\theta)+e_2(\theta)}{\alpha}}.
\end{equation}
For $e_i=\E_\theta e_i(\theta)$ and $e=e_1+e_2\leq1$ this yields
$\E_\theta\Omega(W)\leq\sqrt{\beta}+(\sqrt{3}+2)e^{1/4}$,
using a uniform upper bound for $\beta$ if dimensions vary.
Both means use $\Phi(I/d)$ by \eqref{eq:choi}.
\end{lemma}
\begin{proof}
Let $P$ be the product of the local spectral projections of $D,E$
onto $[0,\alpha]$. Then
$\Omega(I-P)\leq(e_1(\theta)+e_2(\theta))/\alpha$.
On its range $PBCP=(PBP)(PCP)$ because each projection commutes with
the other receiver's algebra. Thus \eqref{eq:effects}--\eqref{eq:insert}
hold for the compressed local effects with joint operator $PWP$.
In the next display each letter denotes its compression. In particular
$ST$ is the product of the compressions, with no assumption that
compression preserves that product. Since $\norm{D},\norm{E}\leq\alpha$,
\[
  ST=UV+DT+SE-DE,\qquad \norm{ST}\leq\beta+2\alpha+\alpha^2 .
\]
From $W\leq S$ the map $\sqrt S\,x\mapsto\sqrt W\,x$ extends by
continuity and zero on the orthogonal complement to a contraction.
Use this factorization and the adjoint one for $T$ to obtain
$\norm{W}\leq\norm{\sqrt S\sqrt T}\leq\sqrt{\norm{ST}}$.
Indeed $\norm{\sqrt S\sqrt T}^2$ is the spectral radius of $ST$
by the equal nonzero spectra of reversed products.

In the original quadratic form replacing a representing vector $\psi$
by $P\psi$ costs at most $2\norm{(I-P)\psi}$ by the triangle inequality.
We do not renormalize $P\psi$. This proves \eqref{eq:means}.
Average by Jensen, then set $\alpha=\sqrt e$ and use
$2\alpha+\alpha^2\leq3\alpha$, taking a limit for $e=0$.
\end{proof}

\section{Identical questions and a pair of words}\label{sec:identical}

In the identical game the receivers see the same question even on a
fresh draw. We represent the two branches by two words at the same
key and use a binary comparison to bound the probability that both
receivers identify the branch.

\subsection{A binary comparison}

For qubit spaces, Behera, \c{C}akan and Goyal~\cite[Lemma~11]{BCG26}
bound the excess by $\sqrt{d_0\sum_j p_j^2}/2$ for index probabilities
$p_j$. Uniform indices give exactly \eqref{eq:binary}. The observable
overlap of Bhattacharyya, Broadbent and Culf~\cite[Appendix~A,
Theorem~5]{BBC26} is $d_0/M$ in this case. We give the overlap and
disagreement argument of~\cite[Secs.~4.2--4.3]{ARS26}
and~\cite[Sec.~5]{Rag26} in full.

\begin{lemma}[Binary comparison]
Let $P_j$ be traceless Hermitian unitaries in dimension $d_0$ with
$\tr(P_iP_j)=d_0\ind[i=j]$ for $M$ indices. A channel receives
$(I+(-1)^bP_j)/d_0$ for uniform $j$ and an independent fair bit $b$.
Both receivers learn $j$ after separation and try to identify $b$.
Their joint score is at most
\begin{equation}\label{eq:binary}
              \frac{1}{2}+\frac{1}{2}\sqrt{d_0/M}.
\end{equation}
\end{lemma}
\begin{proof}
Let $B_j,C_j$ be the Hermitian contractions giving the two
output signs. Put
\[
\begin{aligned}
 S&=\E_j P_j^{\trans} B_j,& T&=\E_j P_j^{\trans} C_j,&
 A&=\E_j B_jC_j,\\
 R&=I-A,&Y&=S+T,&Y_-&=S-T .
\end{aligned}
\]
Expanding the two success effects and averaging $b$ in
\eqref{eq:choi} gives the score $1/2+\Omega(Y-R)/4$. By
orthogonality the column bound for $S$ is
$d_0M^{-2}\sum_j B_j^2\leq(d_0/M)I$, and similarly for $T$. Every
$A^l$ has cost at most one, so \eqref{eq:insert} gives
$\norm{SA^lT}\leq d_0/M$.

For $v,w\in[-1,1]$ one has $1-vw\geq|v-w|$ by squaring. Use the
joint spectrum of the three separate factors at each $j$ and average
to get $R\pm Y_-\geq0$. Thus the block matrix with $R$ on the diagonal
and $Y_-$ off the diagonal is positive. Increase its lower diagonal by
$\lambda I$ for $\lambda>0$ and complete the square to obtain $Y_-HY_-\leq R$
with $H=(R+\lambda I)^{-1}$. Positivity of
$(Y-H^{-1})H(Y-H^{-1})$ implies
\[
   2(Y-R)-\lambda I\leq YHY-Y_-HY_-
       =2(SHT+THS)\leq\frac{4d_0}{M\lambda}I .
\]
The final bound uses the expansion
$H=\sum_{l\geq0}A^l/(1+\lambda)^{l+1}$. Taking
$\lambda=2\sqrt{d_0/M}$ proves \eqref{eq:binary}.
\end{proof}

\subsection{Two words with one shift}

We use the change of variables from~\cite{PW27} to apply the binary
comparison in the presence of the conditional list.

\begin{lemma}[Two words and classical side information]
For fixed $z,u_0,u_1$, let the channel receive \eqref{eq:carrier}
for $u_b$, a uniform $k$ and a fair independent $b$. After separation
both receivers may learn $k$ and classical data sampled jointly from
a kernel of $k$ independent of $b$. Given $k,b$, these data are
independent of state preparation and the strategy. No purification
of the mixed suffix is supplied. Then
\begin{equation}\label{eq:pair}
   \Pr[\text{both identify }b]\leq\frac{1}{2}+\frac{1}{2}\sqrt{2^{1-s}}.
\end{equation}
\end{lemma}
\begin{proof}
One can sample the additional data as a table indexed by $k$,
independently of the game, and fix the table. Equal words give the
claim directly. Otherwise choose an invertible binary linear change
$y=P(v,j)$ with $(u_0+u_1)\cdot P(v,j)=j$ for one bit $j$. A basis
of the kernel and one vector outside it provide the columns of $P$.
The second suffix can be appended mixed and its controlled shift
performed by a channel knowing $z$. Omit it for now and write
\[
 \begin{aligned}
 AP&=[A_0\mid a_1],\qquad BP=[B_0\mid b_1],\\
 f(P(v,j))+u_0\cdot P(v,j)&=f_0(v)+j(\tau+\gamma\cdot v).
 \end{aligned}
\]
The new columns and coefficients are jointly uniform. The substitution
is bijective on binary functions of degree at most two vanishing at
zero, with squares reduced to linear terms. Set
$\gamma'=\gamma+B_0^{\trans} a_1$. Given $A_0,B_0,f_0,\gamma'$ the
triple $a_1,b_1,\tau$ remains uniform. Fix also $\tau$, independent
of the index and branch. First form
\[
  \frac{\ket{0}\psi+(-1)^{b+\tau}\ket{1}W(a_1,b_1)\psi}{\sqrt{2}},
\]
and then apply the fixed isometry
\[
 \ket{j}\psi\ \longmapsto\
  2^{(1-t)/2}\sum_v(-1)^{f_0(v)+j\gamma'\cdot v}
        \ket{P(v,j)}W(A_0v,B_0v)\psi .
\]
The correction in $\gamma'$ cancels the sign $j(B_0v)\cdot a_1$
in the product of Pauli operators. With the first suffix mixed, the
input to this isometry is the binary state for the reflection
\[
     \begin{pmatrix}0&W(a_1,b_1)^\dagger\\ W(a_1,b_1)&0\end{pmatrix}
\]
up to the fixed sign $(-1)^\tau$. These $2^{2s}$ reflections in
dimension $2^{s+1}$ are orthogonal by disjoint shifts or character
cancellation. The initial channel needs no hidden index, and after
separation the index and fixed data determine $k$. Applying
\eqref{eq:binary} proves \eqref{eq:pair}.
\end{proof}

In the ideal identical game the question record has the same law in
both branches. A hit encodes $0^n$ at its key. On a fresh draw the
issued state averages over its own independent inner key to $I/d$.
Completeness realizes this as a uniform alternative word at the
\emph{question's} key. Fix the alternative word and $z$. Given $k$,
the list and shared question follow one branch-independent kernel.
Apply \eqref{eq:pair}, average and add \eqref{eq:records}.

\section{Different rows and independent questions}\label{sec:independent}

Fix the headers, permitted public coins and branch-independent row
pair. Use \eqref{eq:effects} with the two yes effects of one ideal
hit record $\widehat\omega$, including its question kernels. The rows
may differ. Fresh independent records give means $D,E$.
We integrate over $z$ here since \eqref{eq:covariance} holds uniformly.

Both comparisons use the same inverse. Set
$g_+=(I-D)(I-E)+DE$, $g_-=(I-D)E+D(I-E)$ and
$G_\pm=g_\pm+\delta I$. The joint spectrum gives $0\leq g_\pm\leq I$.
Since
\[
  2G_\pm=(1+2\delta)I\pm(2D-I)(2E-I),
\]
the geometric series in the two local contractions has cost
$\mathcal C(G_\pm^{-1})\leq2\sum_{l\geq0}(1+2\delta)^{-l-1}=1/\delta$.

\subsection{Opposite hit indicators}

The fresh draw is independent of the hit in each orientation. Twice
the score operator is
\[
 S(I-E)+(I-D)T=I-g_++U(I-E)+(I-D)V .
\]
Each correction is at most $g_+$ since $U\leq I-D$, $V\leq I-E$
and the relevant factors commute. Conjugate them by $G_+^{-1/2}$
to obtain Hermitian $P,Q\leq I$. In $PQ$ the insertion between
$U,V$ has cost at most $1/\delta$, and the two outer factors together
cost at most $1/\delta$ in norm. Thus \eqref{eq:insert} gives
$\norm{PQ}\leq\beta\delta^{-2}$.

Projecting on the two outer sides gives $\norm{P_+Q_+}\leq\norm{PQ}$.
Hence $Y=P_++Q_+$ satisfies $Y^2\leq Y+2\norm{PQ}I$, whence
$P+Q\leq(1+2\norm{PQ})I$ by scalar comparison. Undoing the congruence
with $\norm{G_+}\leq2$ bounds the score by
\begin{equation}\label{eq:opposite}
             \frac{1}{2}+\frac{\delta+4\beta\delta^{-2}}2.
\end{equation}

\subsection{A common indicator and independent fresh alternatives}

Twice the score operator is $W+(I-D)(I-E)$. Only the fresh term
factors, by independence of the values and the local kernel coins.
Matching marginal laws alone would not suffice. We will show
\begin{equation}\label{eq:target}
 \begin{aligned}
    H_0&=D+E-DE-W\ \geq-\varepsilon I,\\
    \varepsilon&=\delta+2(\delta^{3/2}+\delta^2+16\delta^3).
 \end{aligned}
\end{equation}
Write $A_0=(I-D)E$, $A_1=D(I-E)$, $g=g_-=A_0+A_1$, $G=G_-$ and
\[
 K_0=G^{-1/2}(H_0+\delta I)G^{-1/2},\qquad
 X_0'=UG^{-1/2},\quad X_1'=VG^{-1/2},\quad \tau=\delta^2 .
\]
Since $H_0$ is a difference of effects, $\norm{K_0}\leq2/\delta$.
We isolate the directions where one $X_i'$ is large. A uniform
spectral interval on the remaining space will let us approximate its
inverse by a short polynomial and bound the interaction of the two ends.
The bounds $W\leq S,T$ give
\begin{equation}\label{eq:lower}
       H_0\geq A_0-U,\qquad H_0\geq A_1-V .
\end{equation}
Let $a_*=\tau/\sqrt{\delta}$. For a unit vector $v$, put
$w=G^{-1/2}v$, so $\norm{w}\leq1/\sqrt{\delta}$ and $\ip{w}{gw}\leq1$.
If $\norm{X_i'v}\leq\tau$ for one index, \eqref{eq:lower} gives
$\ip{v}{K_0v}\geq-a_*$. If both bounds hold, then
\begin{equation}\label{eq:middle}
        \tfrac{1}{2}-a_*\leq\ip{v}{K_0v}\leq20 .
\end{equation}
Average \eqref{eq:lower} for the lower bound. For the upper bound
write $H_0=A_0-U+R_0$. Here $0\leq R_0=S-W\leq S$ and
$R_0\leq I-T$ by $W\geq S+T-I$. Take $P=\ind[E<1/2]$ and
$Q=\ind[D\geq1/2]$. On $P$, $D\leq2g$ and $P$ commutes with $U$,
so $\ip{Pw}{R_0Pw}\leq2+a_*$ using $\norm{Uw}\leq\tau$.
On $Q$ use $I-E\leq2g$, commutation with $V$ and $R_0\leq I-T$
to get the same bound. The vector $(I-P-Q)w$ is supported where
$D,E$ lie on opposite sides of $1/2$, hence $g\geq1/2$ and its
squared norm is at most two. Apply $\sqrt{R_0}$ to the three
summands of $w$ and use squared Cauchy--Schwarz to get
$\ip{w}{R_0w}\leq18+6a_*$. Since $A_0+\delta I\leq G$, the upper
bound is $19+7a_*\leq20$.

\paragraph{Controlling mixed products.}
For $0\leq j\leq J$, \eqref{eq:insert} gives
\begin{equation}\label{eq:powers}
 \begin{aligned}
 \norm{X_1'K_0^j(X_0')^\dagger}
 &=\norm{VG^{-1}\bigl((H_0+\delta I)G^{-1}\bigr)^jU}\\
 &\leq\beta\delta^{-1}\bigl((4+2^t)/\delta\bigr)^j .
 \end{aligned}
\end{equation}
Indeed $G^{-1}$ has cost at most $1/\delta$, $D+E-DE+\delta I$
at most four, and $W$ at most $2^t$ by \eqref{eq:effects}.

\paragraph{Two orthogonal ends.}
Put $b_*=(4+2^t)/\delta$ and take the spectral projections
\[
 \Pi_0=\ind[|X'_0|>\tau],\qquad
 \Pi_1=\ind[|X'_1(I-\Pi_0)|>\tau/2],\qquad
 \Pi_*=I-\Pi_0-\Pi_1 .
\]
The second cutoff annihilates $\Pi_0$. Inverting the selected singular
values in the polar decompositions gives $\Pi_0=(X'_0)^\dagger L_0$,
$\Pi_1=L_1 X'_1(I-\Pi_0)$ with norms of $L_0,L_1$ at most
$1/\tau,2/\tau$. By \eqref{eq:powers} at zero,
$\norm{X'_1\Pi_0}\leq\beta\delta^{-3}\leq\tau/2$ since
$\beta\leq2^{1-10n}$.
Adding the residual on $I-\Pi_0$ gives $\norm{X'_1(I-\Pi_1)}\leq\tau$,
and $\norm{X'_0(I-\Pi_0)}\leq\tau$ by construction.
Thus $K_0+a_*I$ compresses positively off either end, and on $\Pi_*$
its compression $A_*$ satisfies $I/2\leq A_*\leq21I$ by \eqref{eq:middle}.
Expanding $I-\Pi_0$ in $\Pi_1$ and using \eqref{eq:powers} at $j$
and zero gives, for $0\leq j\leq J$,
\begin{equation}\label{eq:ends}
 \norm{\Pi_1K_0^j\Pi_0}
 \leq 2\tau^{-2}\beta\delta^{-1}(b_*^j+\norm{K_0}^j)
 \leq 4\beta\delta^{-5}b_*^j .
\end{equation}

\paragraph{Eliminating the middle.}
Complete the square in the middle variable. The Schur complement
has positive diagonal blocks by the two compressions. Its cross block is
\[
 \Pi_1 K_0\Pi_0-\Pi_1K_0\Pi_* A_*^{-1}\Pi_*K_0\Pi_0 .
\]
Expand $A_*^{-1}=22^{-1}\sum_{l\geq0}(I-A_*/22)^l$.
For $l\leq J-2$ expand the $l+1$ middle projections as $I-\Pi_0-\Pi_1$
and the $l$ intervening factors as $(1-a_*/22)I-K_0/22$.
There are at most $3\cdot6^l$ terms, each with coefficient of modulus
at most one and at most $l+2$ copies of $K_0$. Reading from the right, the
first $\Pi_1$ follows a $\Pi_0$ across a power covered by \eqref{eq:ends}.
Bound all remaining copies by $b_*$. Including the direct block gives
\[
\begin{aligned}
 4\beta\delta^{-5}\left(b_*+\frac3{22}
     \sum_{l=0}^{J-2}6^l b_*^{l+2}\right)
 &\leq 4\beta\delta^{-5}(6b_*)^J\\
 &\leq 2^{3-5n-J(4n+2)}\leq\delta^2 .
\end{aligned}
\]
Indeed the sum is at most twice its last term. Dividing the
parenthesis by $(6b_*)^J$ thus gives at most $1/36+6/(22\cdot36)$.
Use $6b_*\leq2^{t+n+6}$ and $s=r+10n+J(t+5n+8)$. The large factors
multiply only the statistical covariance. The inverse tail costs at most
$4(87/88)^{J-1}\leq4\delta^5$ since $\norm{I-A_*/22}\leq87/88$,
$(87/88)^{88}<1/2$ and $J-1\geq5\cdot88n$. The end factors cost
$(2/\delta)^2$, giving $16\delta^3$. A Hermitian off-diagonal pair
has norm equal to that of its cross block by squaring. Restoring
the positive square gives $K_0\geq-(a_*+\delta^2+16\delta^3)I$,
also for empty subspaces. Undo the congruence with $\norm{G}\leq2$
to obtain \eqref{eq:target}.

\subsection{Conclusion for membership}

The common-bit score is at most $(1+\varepsilon)/2$. The single
branch-independent row-pair law makes the independent game the equal
mixture of the common-bit and opposite games. Since $s\geq r+10n$,
both excesses in \eqref{eq:pair} and \eqref{eq:opposite} are at most
$\delta$. Restoring \eqref{eq:records} bounds every score by
\begin{equation}\label{eq:membership}
        \frac{1}{2}+\varepsilon+3\Delta+2\max_j\Delta_j+2c_0 .
\end{equation}
For public compute-and-compare the evaluator first computes the
circuit output and reads at that value. The preimage kernels of
$\Exp_{\mathrm{mem}}$ extend the question laws by the same stochastic
maps, preserving the distance bounds and \eqref{eq:covariance}.
This proves Theorem~\ref{thm:membership} under A and B on the output list.

\section{A hidden-prefix tree with public-suffix puncturing}\label{sec:tree}

For hidden-prefix GGM we encode the seed that unmasks a forest of
authorized subtrees. We first prove the two classical claims of
Theorem~\ref{thm:prf} without any source condition.

\subsection{A finite generator from the same LWE assumption}

We use the finite stream construction of \cite[Sec.~7.1]{PW27}.
With $p_0=4n$ and $c=2w+2$, setup samples a fresh public
$p_0$-by-$n$ matrix $M_\star$ over $\mathbb Z_q$. The generator
parses a uniform $\kappa$-bit seed into a uniform modular vector
$\lambda$ and $p_0c+2n$ sampling bits. This accounts for all
$na+p_0c+2n=\kappa$ bits. The generator represents
$M_\star\lambda+e\bmod q$ in $p_0a$ bits, retains the first
$\kappa$ bits as its next state and emits the remaining $(28w-10)n$
bits. Iteration uses the same matrix. We denote the map from the
initial seed to the first $l$ emitted bits by $\Gen_l$.

The sampler truncates each error coordinate to $[-n^2,n^2]$.
The two tails have total mass at most $4\exp(-n^2/2)$. For each
retained $j$, we write $x=j^2/(2n^2)$ and approximate $\exp(-x)$
by the reciprocal of the Taylor sum for $\exp(x)$ through degree
$16n^2-1$. The bounds $x\leq n^2/2$, $i!\geq(i/\exp(1))^i$ and
$\exp(1)<3$ put the first omitted term below $8^{-16n^2}$.
Subsequent ratios are at most $1/32$, so the tail is at most
$2\cdot8^{-16n^2}$. The sum is at least one, hence this also bounds
the reciprocal's relative error. Normalizing the rational weights
costs at most $4\cdot8^{-16n^2}$ in variation per coordinate.

A single uniform binary fraction on the grid with $p_0c+2n$ bits
selects a half-open interval of the product distribution in
lexicographic order. Since $2n^2+1\leq2^c$, there are at most
$2^{p_0c}$ intervals. Rounding changes each mass by at most one grid
unit. The total variation error is at most
\[
  \nu=p_0\bigl(4\exp(-n^2/2)+4\cdot8^{-16n^2}\bigr)+2^{-2n}.
\]
Successively subdividing the current interval uses only polynomial-bit
rational arithmetic. There are polynomially many single-coordinate
weights of polynomial bit length and $p_0$ subdivision levels.

One step on a hidden uniform seed given $M_\star$ costs the LWE
gap plus $\nu$. Replace steps from the first onward, including each
retained state. The reduction samples earlier emissions, inserts the
challenge at a step with an independent hidden uniform input, then
generates the suffix from its retained bits. Thus the loss is at most
the step count times the one-step gap.

For every polynomial sequence of comparisons, pad to a polynomial
upper bound with identity steps and choose the step uniformly.
The signed acceptance differences telescope, giving one uniform
reduction. An exponentially fine dyadic approximation to the index
law costs negligible error.

\subsection{Classical evaluation and public-suffix puncturing}

Setup first samples $(Z,X)$ and, in $\Exp_{\mathrm{sel}}$, fixes
the forbidden list. Only then does it sample a uniform $\kappa$-bit
master seed $\sigma$ and fresh independent generator matrices. The
two halves of $\Gen_{2\kappa}$ give the child seeds in a GGM
tree~\cite{GGM86}. Evaluation follows the $N+p$ input bits from
the root and applies $\Gen_b$ to the leaf seed to obtain
$P_\sigma(x,y)$. The public generator matrix is independent of the
address maps. We use another independent matrix of the same dimensions
for the pad. We will need two forms of the tree argument.

\paragraph{Fixed nodes.}
For a polynomial family of prefix-incomparable nodes specified
independently of the master seed and generator matrix, we can replace
their seeds jointly by independent uniform seeds given the node
addresses. We expand the trie of paths to these nodes, replacing each
internal expansion before those of its children. At each replacement
the input seed is uniform, hidden and never disclosed separately.
The reduction can simulate all subsequent steps from the resulting
child strings. The number of replacements is at most the total path
length. One further generator comparison per selected leaf gives
output words in place of leaf seeds. Repeated occurrences of a node
use the same value.

\paragraph{Adaptive classical queries.}
Replace levels from the root down. At each depth order new prefixes
by first request and cache every expansion. Earlier levels now supply
independent uniform seeds. Defer each such seed until its first visit,
so the previous transcript and the adaptive choice of this prefix do
not depend on it. Use the challenge for this expansion and generate
descendants from its outputs. For $Q$ queries there are at most
$Q(N+p)$ changes plus $Q$ leaf expansions. This gives a
consistent random function for adaptive classical queries, including
those chosen by a QPT test.

\paragraph{The constrained key.}
Tree delegation and constrained PRFs have been studied by Kiayias
et al.~\cite{KPTZ13}, Boneh and Waters~\cite{BW13} and Boyle,
Goldwasser and Ivan~\cite{BGI14}. Here the constrained key consists
of the policy and the seeds of the subtrees left by public-suffix
puncturing.
\begin{definition}[Classical key for public-suffix puncturing]
Within row $i$ let $\mathcal L_i$ consist of the maximal suffix
subtrees avoiding the deleted leaves $D_i$, represented by their
prefixes. For $D_i=\varnothing$ the sole prefix is the empty string.
Otherwise take the children outside the trie of deletions whose parent
is in that trie. Each allowed suffix exits the trie at exactly one such
child. There are at most $p|D_i|$ of them, possibly none. The nodes
$X_i\cat l$ for $l\in\mathcal L_i$ form a prefix-incomparable family
across all rows. Let $R$ now denote the concatenation of their
$\kappa$-bit seeds in row order and then lexicographic order. Its
public bit length is $B=\kappa\sum_i|\mathcal L_i|$.

The classical constrained key includes $X$, the suffix policy and $R$.
It evaluates from the unique covering node or rejects outside
$\mathcal A_X$.
\end{definition}

For the selective single-key experiment in the syntax of~\cite{BW13},
the distinct forbidden leaves and the covering nodes together form
a fixed prefix-incomparable family. Replace all their seeds, then
the forbidden leaf outputs, by independent uniform strings. Keeping
those answers uniform, reverse the changes on the authorized nodes.
This restores the true key and policy with independent forbidden
answers. Independent randomized postprocessing of that key preserves
the guarantee. This and the separate adaptive argument prove item~1.

\subsection{The protected program and the order of the hybrids}\label{sec:order}

\begin{protocol}{Scheme 2. Hidden-prefix GGM with public-suffix puncturing}
\emph{Issue.} Compute the cover and $R$ for the sampled policy.
Form the offsets \eqref{eq:offsets} for $X$ and draw an independent
uniform $\kappa$-bit string $v$. Issue \eqref{eq:carrier} with
$u=0^n\cat v$ and publish the additional header
\begin{equation}\label{eq:mask}
                      C=R\oplus\Gen_B(v).
\end{equation}
Publish the ordered suffix partitions, maps and generator matrices.
Keep $X,v,R,\sigma$ private.

\emph{Evaluate.} On an authorized input $(x,y)$ the row
read recovers $v$. The evaluator computes $R$ by undoing the mask,
uses the unique covering seed in that row, copies the output and
uncomputes. The rejection and restoration rules are those of
Section~\ref{sec:encoding}. The ordinary input furnishes the candidate
address. Nothing is added to the credential after issue.
\end{protocol}

Fix a QPT strategy. We compare joint scores first, then local means,
because the seed $v$ occurs in both the mask and the register.

\paragraph{Step 1. The forest in the joint experiment.}
Replace the frontier $R$ by independent uniform seeds jointly in the
header and all authorized evaluations. Given $X$, the fixed-node
reduction samples $v$, issues the register, forms \eqref{eq:mask},
runs the split and generates and scores questions from this same
forest. In particular the decision sampler sees the current authorized
oracle throughout. No master seed is required. Write $\xtree$ for
the resulting averaged joint-score gap.

\paragraph{Step 2. The address distribution at fixed headers.}
Uniform $R$ makes $C$ uniform independently of $v$ and the address
data given the public dimensions and matrices. Equivalently draw $C$
first and put $R=C\oplus\Gen_B(v)$. Idealize the issued addresses
at cost $\Delta$ by Section~\ref{sec:records}. For the public headers
$\hdr$ including $C$ and $\theta=(\hdr,z,v)$ this gives
\[
  \Pr[k=k_0\mid\theta]=2^{-L}\qquad(k_0\in\bits^L).
\]
Apply \eqref{eq:covariance} and \eqref{eq:means} here at fixed
$u=0^n\cat v$. The covariance uses only $k$. The setup $\omega$
also includes the conditional list from $Q_G$ and the forest determined
by $C,v$. The effects can depend on these fields and on the questions
in $\widehat\omega$. Only after this estimate do we average over
$v,z,\hdr$ by Jensen.

\paragraph{Step 3. The pad in the two mean scores.}
In the resulting averaged means $\Phi$ receives $I/d$. Thus no
encoding of the unknown pad seed is required. Section~\ref{sec:scores}
replaces the pad only there. We add $\xtree+\Delta$ once to the
joint bound when returning to the actual experiment.

\paragraph{The marginal before questions.}
In step~2 averaging over $k$ at fixed $z,u$ leaves $I/d$. Given
the public context, a simulator samples public matrices and maps,
independent uniform offsets and an independent uniform $B$-bit $C$,
then supplies $I/d$. For efficient tests without list or questions
this costs a tree gap and $\Delta$. Standalone membership omits $C$
and costs only $\Delta$. This is a marginal for a sampled list and
supplies no conditional simulator for a disclosed policy.

\section{Joint scores on authorized inputs}\label{sec:scores}

Use step~2 of Section~\ref{sec:order}. At each pre-question setup
$\omega$, $x$ denotes the full input and $f(x)$ its label from $R$.
We give one reduction for the averaged means of \eqref{eq:means}.
Average dimension-dependent costs over $Z$ as for $\Delta$.

\paragraph{A local test on the mixed input.}
For receiver $i$ consider a local effect on $\Phi(I/d)$ whose
expectation can be estimated by a QPT test using the headers, local
output and independent draws with labels from the current oracle.
First restore the true addresses and list. The expectation lies in
$[0,1]$, so the cost is at most $\Delta$.
The reduction samples $(Z,X)$, maps and offsets, draws $C$ uniformly,
runs the splitter on $I/d$ and keeps output $i$. It can draw each
$(x,d')$ from $\Lambda_i$ by projecting a fresh sampler run with a
zero oracle. The marginal is invariant under every oracle replacement.
For decisions it generates each candidate with a fresh fair coin,
using $f(x)$ or an independent uniform word as in $p_i^\omega$.

To supply the labels, XOR a pad challenge with $C$ to form the
forest. The seed $v$ enters nowhere else. A uniform challenge gives
independent uniform frontier seeds even given $C$. Now replace the
requested labels by a consistent random function using the tree
comparison below those nodes. The paths can be drawn in advance
from $(X,Z)$, with repeated leaves cached and real candidates produced
in order. All gaps are averaged over setup and draws. Use separate
gaps for the two statistics below.

\subsection{Recovery of both full words}

Append the actual pair $(q_1,q_2)$ to $\omega$. At fixed
$\theta=(\hdr,z,v)$ the correct-word effects give
\[
 W=\E_{\widehat\omega\mid\theta}
   [R_\omega B(q_1,\omega)C(q_2,\omega)] .
\]
Thus $\Omega(W)$ already scores the coupling. The two means use just
$\Lambda_1,\Lambda_2$ by iterated expectation. No realized pair is
fixed in \eqref{eq:covariance}. Each local test needs one label,
uniform and independent of the answer after the comparisons. Hence
\begin{equation}\label{eq:word}
       e_i\leq 2^{-b}+\Delta+\xi_{\mathrm{pad}}+\xi_{\mathrm{leaf}},
\end{equation}
where the gaps bound the respective changes for either word test.
For $e=e_1+e_2\leq1$ the averaged two-mean estimate gives directly
\[
 \Pr[\Exp_{\mathrm{word}}=1]\leq
 \xtree+\Delta+\sqrt{\beta}+(\sqrt{3}+2)e^{1/4}.
\]
For $b=\omega(\log n)$ the right side is negligible, even for fixed
suffixes and unequal marginals. This proves item~2.

\paragraph{A separate comparison for arbitrary local laws.}
For comparison with~\cite{AKL23}, a coupled success effect $J_c$ at fixed
$\omega$ lies below each of the two commuting marginal effects $A,B$.
Add $\epsilon I$ to all three, denoting the results by primes.
Then $J_c'(A')^{-1}J_c'\leq J_c'\leq B'$ by inverse order.
Conjugate by $(A')^{-1/2}$ and use monotonicity of the square root,
which follows by inverse order in
$\sqrt x=\pi^{-1}\int_0^\infty (1-t/(x+t))\,dt/\sqrt t$ for $x>0$.
Undoing the congruence and sending $\epsilon$ to zero gives
$J_c\leq\sqrt{AB}$. Since $AB$ scores independent questions,
Cauchy--Schwarz in the state and Jensen over setups give
$p_{\rm coupled}\leq\sqrt{p_{\rm ind}}$. This comparison is
unnecessary for words and would lose the half baseline for bits.

\subsection{Bit prediction and real-or-random decisions}

We use signed reflections as in~\cite{PW26}. Purify both receiver
circuits and include clean work registers in the splitter's outputs.
On visible question $q$ conjugate the output sign by the local unitary
to obtain a reflection $B_i(q)$. The correct sign $a_i$ is positive
for bit zero or for the real coin, even on chance matches.
At each fixed $\omega$ define
\begin{equation}\label{eq:signs}
       H_i^{\rm sign}=\E\,a_iB_i(q),\qquad
       \mathcal T_i(Y)=\E\, B_i(q)YB_i(q).
\end{equation}
Use $\Lambda_i$ for prediction and $p_i^\omega$ for decision.
The signed mean is a Hermitian contraction. The positive unital map
$\mathcal T_i$ may depend on $f$ through the candidate.

For polynomially bounded counts $j_1,j_2$ efficiently fixed or sampled
independently, we claim negligible expected mass of
\begin{equation}\label{eq:signmass}
          \mathcal T_1^{j_1}((H_1^{\rm sign})^2)\otimes
          \mathcal T_2^{j_2}((H_2^{\rm sign})^2)
\end{equation}
on the ideal split state $\Phi(\rho(k,z,u))$. These are local effects
in \eqref{eq:effects}. Their averages use independent local draws
regardless of the actual coupling.

\paragraph{Testing the signed mean.}
Apply \eqref{eq:means}, including any independent counts in the
expectation. In the mixed-input test for $i$, apply the reflections
from $j_i$ independent preliminary questions in sequence. They need
no correct signs, but their real candidates require labels.
Draw two further independent questions $q,q'$ with signs $a,a'$.
On the resulting local state $\sigma_i$ estimate
\[
             aa'\,\Rea\tr\bigl(\sigma_i B_i(q)B_i(q')\bigr).
\]
A controlled product with a $\ket{+}$ control measured in the plus
or minus basis gives this expectation after multiplication by $aa'$.
Averaging the last two draws gives $(H_i^{\rm sign})^2$ exactly.
The preliminary conjugations give $\mathcal T_i^{j_i}$ in the
Heisenberg picture. Purifying and reversing the fixed QPT circuits
requires just one copy of the state. We restored addresses at cost
$\Delta$ for the positive effect. The estimator itself lies in $[-1,1]$.
Its combined change $\xi_i$ is bounded by twice the sum of the pad
and leaf acceptance gaps for this test, including all preliminary
labels, by mapping an outcome $y$ to acceptance with probability
$(1+y)/2$.

\paragraph{Fresh labels.}
Let $c_i=\E_{X,Z}\sum_x \Pr[x_i=x\mid X,Z]^2$, summing out
visible data and candidates. Given $(X,Z)$ all inputs in this test
are independent draws from one marginal. Only repetitions involving
a final input matter. The final inputs may coincide or repeat one
of at most $j_{\max}$ preliminary inputs, with total probability
at most $(2j_{\max}+1)c_i$ after averaging.

Otherwise, given inputs, visible policy data and preliminary history,
both final labels of the random function are independent uniform
words. For prediction each sign is fair. For decisions the real and
random candidates have the same uniform law, so each coin remains
fair given its candidate. The final labels and local coins are mutually
independent before forming the candidates. Thus the conditional signed
product has expectation zero. This uses repeatability
at every oracle and setup. We obtain
\begin{equation}\label{eq:collision}
           e_i\leq\Delta+\xi_i+(2j_{\max}+1)c_i.
\end{equation}
Together with \eqref{eq:means} this proves \eqref{eq:signmass}.
The referee's local tests give no extra labels to the strategy.

For independent questions, $(I-H_1^{\rm sign})(I-H_2^{\rm sign})\geq0$
bounds joint success by $I/2+H_1^{\rm sign}H_2^{\rm sign}/2$ in
operator order. Cauchy--Schwarz and \eqref{eq:signmass} at zero
counts suffice in that case.

\subsection{Coupled questions, including identical ones}

We show that \eqref{eq:signmass} for every such choice of counts
implies score at most $1/2+\negl(n)$ for \emph{every} allowed
coupling. In the common-mask argument of~\cite{PW26} the resolvent
controls local conjugations. The parallel sum splits the vector so
that the cross term can be estimated one marginal at a time.

For any efficiently chosen inverse-polynomial dyadic
$\eta\in(0,1/2]$ set
\[
 U_i=\eta\sum_{j\geq0}(1-\eta)^j\mathcal T_i^j((H_i^{\rm sign})^2),
 \qquad L_i=U_i+\eta^2 I .
\]
The expected mass of $U_1U_2$ is negligible by \eqref{eq:signmass}.
The two independent geometric counts can be capped at
$\lceil n/\eta\rceil$ in the local tests, changing this mass by at
most $2(1-\eta)^{\lceil n/\eta\rceil}\leq2\exp(-n)$. Unitality gives
\[
 L_i-(1-\eta)\mathcal T_i(L_i)=\eta(H_i^{\rm sign})^2+\eta^3 I ,
\]
so $\eta(H_i^{\rm sign})^2\leq L_i$ and
$\mathcal T_i(L_i)\leq L_i/(1-\eta)$.

At fixed $\omega$ represent the split state by a unit vector $\psi$.
Use the parallel sum of the two regularized operators to set
\[
  M=(L_1^{-1}+L_2^{-1})^{-1},\qquad
  \psi_i=L_i^{-1}M\psi,\qquad h_0=\ip{\psi}{M\psi}.
\]
By joint functional calculus on the commuting $L_i$,
$\psi_1+\psi_2=\psi$, $\norm{\psi_i}\leq1$ and
$\ip{\psi_1}{\psi_2}$ is real and nonnegative. The parallel sum is
bounded by the smaller scalar on the joint spectrum, so
$M\leq\eta^2 I+\sqrt{U_1U_2}$ and $ML_i^{-1}M\leq M$.
Cauchy--Schwarz and averaging give
\[
 \E h_0\leq\eta^2+\negl(n),\qquad
 \eta\norm{H_i^{\rm sign}\psi_i}^2\leq\ip{\psi_i}{L_i\psi_i}\leq h_0 .
\]

For the actual coupled draw, the local success projections are
$P_i=(I+a_i B_i(q_i))/2$ and the joint success effect is
$W'=\E P_1P_2$. The diagonal contribution of $\psi_i$ is at most
$(\norm{\psi_i}^2+\norm{H_i^{\rm sign}\psi_i})/2$ since $P_1P_2\leq P_i$.
For the cross term we use $\Xi=(L_1L_2^{-1})^{1/2}$ as the weight
in Cauchy--Schwarz, obtaining
\[
  2\Rea\E\ip{P_1\psi_1}{P_2\psi_2}
    \leq\E\norm{\Xi P_1\psi_1}^2+\E\norm{\Xi^{-1}P_2\psi_2}^2 .
\]
The first expectation is over the first marginal. In the expansion
of $P_1\Xi^2P_1$ we use $\Xi^2\psi_1=\psi_2$ and
$\E B_1(q_1)\Xi^2B_1(q_1)=\mathcal T_1(L_1)L_2^{-1}
\leq \Xi^2/(1-\eta)$. This gives
\[
 \E\norm{\Xi P_1\psi_1}^2\leq
 \frac{1+1/(1-\eta)}4\ip{\psi_1}{\psi_2}
       +\frac{1}{2}\Rea\ip{H_1^{\rm sign}\psi_1}{\psi_2}.
\]
Exchanging the receivers gives the bound for the second term.
Use $\norm{\psi_1+\psi_2}^2=1$ and
$(1+1/(1-\eta))/4\geq1/2$ to combine the squared norms and inner
products. The remaining terms sum to at most $2\sqrt{h_0/\eta}$.
Averaging by Jensen gives
\[
          \E\ip{\psi}{W'\psi}\leq
             \frac{1+1/(1-\eta)}4+2\sqrt{\E h_0/\eta}.
\]
After we restore the joint experiment, the score in either game is
at most
\[
 \tfrac12+\xtree+\Delta+\frac{\eta}{4(1-\eta)}
             +2\sqrt{\eta+\negl(n)/\eta}.
\]
If the excess were at least $n^{-d_0}$ infinitely often, we could
fix an integer $D>2d_0+2$ and round $n^{-D}$ down to a power of two
to obtain $\eta$. The count bound would still be polynomial, yet the
excess would be $o(n^{-d_0})$, a contradiction. This proves item~3.

\subsection{A polynomial table of bits}

On a polynomial-size domain we can mask every bit with a single
hidden bit. Even at different inputs both receivers must identify it.

\begin{protocol}{Scheme 3. Hidden-prefix Boolean table with public-suffix puncturing}
\emph{Issue.} If the authorized domain has polynomial size, enumerate its allowed
leaves in canonical row and suffix order and put their true bits in
a vector $M$. The partition allows polynomial-time enumeration by
traversing the covering subtrees. Use the tabulated parameters of
Section~\ref{sec:encoding}. Publish $M\oplus v^{|M|}$, where
$v^{|M|}$ repeats one independent uniform bit $v$. Encode
$u=0^n\cat v$ using the offsets and single register of Scheme~1.
Publish the ordered suffix partitions as in Scheme~2.

\emph{Evaluate.} Apply the row and public-suffix checks of Scheme~1.
On acceptance use $v$ to unmask the indexed entry, copy the bit and
undo the work. The table is computable from the classical constrained key.
\end{protocol}

Apply the fixed-node comparison to all enumerated leaves, using the
same independent uniform bits in the table and for scoring.
The masked table is uniform independently of $v,X,K$ at
fixed context. Idealize addresses at cost $\Delta$. Give both receivers
their indices. Translating their answers by the public entries turns
joint success into identification of the same fair $v$. At fixed key
the list, inputs and indices follow a kernel independent of that bit
and its preparation. Apply \eqref{eq:pair} to the two possible words.
The score is at most $1/2+\sqrt{2^{1-s}}/2+\Delta$ plus the tree gap.
This proves item~4 for prediction only. The mask reveals pairwise XORs.

In the random-function experiment for items~2--4, the visible data may
include $X$ after separation.
Fresh labels remain uniform given $(X,Z)$ and the other distinct labels,
and the table kernel may disclose the list. Earlier disclosure to the
splitter would invalidate conditional key uniformity. This completes
the proof of Theorem~\ref{thm:prf}.

\subsection{One credential for both experiments}\label{sec:shared}

Use Scheme~2 with $t=n+\kappa$, $s=r+10n+J(t+5n+8)$ and recompute
$r,L,\ell$ and the source bounds. Prefix queries return the OR of
row tests. Queries with a suffix use the constrained PRF procedure.
The forest bounds in items~2 and~3 still apply under their respective
hypotheses since $\beta$ decreases. Item~4 uses the separate table.

For membership replace the forest as in step~1 of Section~\ref{sec:order}.
Now $C$ is uniform independently of $K,X,v$. Fix $C,v$ and apply
Sections~\ref{sec:records}--\ref{sec:independent} to $0^n\cat v$.
Returning to the true forest gives the computational bound
\[
 \Pr[\text{both membership answers correct}]
    \leq \tfrac{1}{2}+\varepsilon+3\Delta+2\max_j\Delta_j+2c_0+\xtree .
\]
Only this credential pays the QPT gap $\xtree$ for membership.

\begin{experiment}[Full answers in $\Exp_{\mathrm{mem}}$]
For the shared credential with public-suffix puncturing use only
rows with an allowed suffix.
Append an allowed suffix for the selected row in both branches by
the same public kernel given the row, prefix question and $Z$. Share
this suffix in the identical game. Use independent local kernel coins
on independent alternatives. Two hits may use a joint law with the
prescribed kernels. A hit requires the word and a nonmember
requires rejection. The referee uses the actual policy on accidental
membership.
\end{experiment}

Except on accidental membership, mapping every word to yes and
rejection to no turns correct full answers into correct membership
answers. We include the suffix randomness in the question records
and charge accidental membership only once, as in \eqref{eq:records}.
This proves the corollary for separate experiments without additional
labeled data before separation.

\section{Collision entropy for controlled-Pauli evaluation}\label{sec:barrier}

A valid prefix supplies an address. What if the evaluator receives a
fresh public input, say a uniform ambient string or a sample from a
public domain with polynomially many deletions? For immediately usable
PRFs the goals would be joint score at most $1/2+\negl(n)$ for bits
and negligible joint recovery for long words. We quantify a limitation
of the statistical comparison for \eqref{eq:carrier} by varying the
register alone and keeping the evaluator and classical law fixed.

\subsection{Comparing actual and maximally mixed inputs}

\begin{definition}[Official evaluation and collision deficit]
Let $C$ now denote all classical program data available to the
evaluator, $Q$ its ordinary evaluation question and $Y$ the prescribed
answer in any finite alphabet. These variables may be correlated with
$k,z,u$. In particular the answer and the choice of word may depend
arbitrarily on the key. Conditional on the underlying classical
variables, suppose the initial register is exactly $\rho(k,z,u)$.
The evaluator prepares its private workspace from $C$ alone, independently
of the remaining variables given $C$. It has no other secret input.
Any processing before the question depends only on $C$ and the register.

At each $C,Q$ pull the effect for output $y$ back through the entire
processing and evaluation circuit to get $T_y\geq0$ with
$\sum_y T_y\leq I$. Use the same circuit and classical distribution in
both scores
\[
    p=\E\tr\bigl(\rho(k,z,u)T_Y\bigr),\qquad
    p_{\mathrm{mix}}=\E\tr\bigl((I/d)T_Y\bigr).
\]
Define the collision ratio
\begin{equation}\label{eq:gamma}
 \Gamma=2^L\E_{C,Q,z}\sum_{k_0\in\bits^L}
             \Pr[k=k_0\mid C,Q,z]^2 .
\end{equation}
Equivalently $\log_2\Gamma=L-H_2(k\mid C,Q,z)$ for the convention
$H_2=-\log_2\cp$. This deficit is measured from $L$ uniform bits.
It includes information already in $C,z$ and can be positive even
if the question reveals nothing further. A conditionally uniform key gives $\Gamma=1$.
A key determined by these data gives $\Gamma=2^L$. Neither $u$ nor
$Y$ is required in the conditioning.
\end{definition}

\begin{proposition}[Controlled-Pauli score gap]\label{prop:barrier}
For the carrier and evaluation model above, for every output length,
\begin{equation}\label{eq:barrier}
            |p-p_{\mathrm{mix}}|\leq 2^{1/2-s}\sqrt{\Gamma}.
\end{equation}
If the word is included in the conditioning, the bound becomes
$2^{(1-t)/2-s}\sqrt{\Gamma_u}$ with
$\Gamma_u=2^L\cp(k\mid C,Q,z,u)$.
\end{proposition}
\begin{proof}
Condition on $C,Q,z$. Write $\pi(k,u,y)$ for the resulting joint mass
and $\pi(k)$ for its key marginal. The contribution to the difference,
multiplied by $d$, is
\[
   \sum_{u,y}\sum_k\pi(k,u,y)
                  \tr\bigl((d\rho(k,z,u)-I)T_y\bigr).
\]
For fixed $u,y$ use Cauchy--Schwarz under the auxiliary uniform key
law and \eqref{eq:covariance}, moving the transpose to the test. This
gives
\[
 \abs{\sum_k\pi(k,u,y)\tr\bigl((d\rho-I)T_y\bigr)}
 \leq \left(2^L\sum_k\pi(k,u,y)^2\right)^{1/2}
                    \sqrt{\beta}\,\norm{T_y}_{\hs}.
\]
Use Cauchy--Schwarz over $u,y$. The sum of squared masses is at most
$\sum_k\pi(k)^2$, and the other factor uses
\[
     \sum_{u,y}\norm{T_y}_{\hs}^2
        =2^t\sum_y\tr(T_y^2)\leq2^t d .
\]
Divide by $d$ and average over the conditioning by Jensen. The
coefficient is $\sqrt{\beta\,2^t/d}=2^{1/2-s}$. Fixing the word
in the conditioning removes $2^t$ in the squared bound. No factor
depending on the answer alphabet occurs.
\end{proof}

\paragraph{Statistical error and the threshold.}
The bound also applies up to an additive error when the actual
classical and quantum experiment is within trace distance $\zeta$
of the model, including the public data and prescribed answer.
The two mixed-input experiments retain their respective classical
marginals. Contractivity bounds each change in score by $\zeta$,
so the actual gap is at most $2\zeta+2^{1/2-s}\sqrt{\Gamma}$, with
$\Gamma$ computed in the model. This argument does not require a
multiplicative comparison of collision probabilities under small
changes in total variation.

If the real correctness score is at least $1-\epsilon$, the mixed
score is at most $a$, and $g=1-\epsilon-a-2\zeta>0$, squaring the
gap estimate and taking logarithms gives the necessary condition
\begin{equation}\label{eq:loss}
        \log_2\Gamma\geq 2s-1+2\log_2(1-\epsilon-a-2\zeta).
\end{equation}
At the formal unit-gap endpoint, \eqref{eq:loss} reads
$\log_2\Gamma\geq2s-1$. Exact unit gap is impossible in the finite
model since $I/d$ gives positive weight to every nonzero success effect.
For $g=1-o(1)$ the lower bound is $2s-1-o(1)$. A gap tending to
$1/2$ gives $2s-3+o(1)$, so the score-dependent term matters for
Boolean prediction.

\paragraph{Sharpness of the leading term.}
A constant positive gap requires a collision-entropy deficit of
$2s-O(1)$ bits relative to $L$. A one-bit example shows that the
leading coefficient is sharp for the general carrier family.

In the algebraic family \eqref{eq:carrier} with $t=1$, we use a
fixed $z$, a uniform $k$ and an independent fair word $u$. The key
$k$ is part of the classical data $C$. The question $Q$ is constant
and the target is $Y=u$. The official inverse succeeds
with probability one on the register and $1/2$ on $I/d$. Here
$L=2s+1$ and $\log_2\Gamma=2s+1$ even before the question.
At gap $1/2$ the lower bound is $2s-3$, four bits below the example.
The optimal additive constant and the threshold for the large-$t$
PRF parameters remain open. The inequality gives no sufficient
condition for copy-protection.

\subsection{Several registers}

Conditional on the classical setup, the initial state in this extension
is a product of $m'$ registers of the form \eqref{eq:carrier}. A
common channel then acts on them without any further secret input.
The keys may have any joint law. For each nonempty
$S\subseteq[m']$ we define
\[
    \Gamma_S=2^{\sum_{i\in S} L_i}
             \cp(k_S\mid C,Q,z_{\mathrm{all}}) .
\]
For the score $p_{\mathrm{all}}$ of the product and the score $p_{\mathrm{mix}}$
obtained by replacing all registers by their maximally mixed versions,
\begin{equation}\label{eq:many}
 |p_{\mathrm{all}}-p_{\mathrm{mix}}|
     \leq \sum_{\varnothing\ne S\subseteq[m']}
           \sqrt{\Gamma_S}\prod_{i\in S}2^{1/2-s_i}.
\end{equation}

Expand $d_i\rho_i=I+(d_i\rho_i-I)$ in the product. The empty term
cancels. For each remaining $S$ apply the proof of
Proposition~\ref{prop:barrier} to $T_y$ partially traced over $S^c$
and divided by that complement's dimension. These effects still sum
to at most $I$. At fixed shifts and words, only the auxiliary uniform
key law factors. Its tensor of centered factors has covariance norm
at most $\prod_{i\in S}\beta_i$ by the tensor product identity for
independent second moments. The true joint masses remain coefficients
in Cauchy--Schwarz. The word count $2^{\sum_{i\in S}t_i}$ and
dimension $\prod_{i\in S}d_i$ give the stated summand.

If $s_i\geq s$ and $\Gamma_S\leq2^{b_0|S|}$ for every nonempty $S$,
the right side is at most
\[
             \left(1+2^{(1+b_0)/2-s}\right)^{m'}-1 .
\]
This is negligible for polynomial $m'$ if
$s-b_0/2=\omega(\log n)$. Marginal uniformity alone does not control
the ratios for subsets, particularly with a shared key. Entangled
initial preparations outside the conditional product model and
additional secret-dependent input states require separate analysis.

\subsection{Public and authorized inputs}

\paragraph{Public inputs.}
In an ideal comparison where $k$ is uniform conditional on $C,z$,
any question $Q$ sampled using only $C$ and fresh coins preserves
this conditional law. Consequently $\Gamma=1$ and
$|p-p_{\mathrm{mix}}|\leq2^{1/2-s}$. This includes uniform sampling
on a fixed public prefix with public-suffix puncturing. For our
parameters, a statistical hybrid of negligible cost cannot yield both
nearly perfect honest evaluation and a mixed-input score near $1/2$
for a bit or negligible for a long word.

For immediate Boolean evaluation we average the two local success
effects over conditionally independent public questions at a common
setup. If both official scores on mixed inputs average at least
$1-e$, the product test on the product of mixed inputs has mean
score at least $1-2e$ by the union bound. For any $\eta>0$, its
mean spectral mass at eigenvalues at least $1-\eta$ is at least
$1-2e/\eta$ by Markov's inequality applied to the deficit. Thus the
comparison also precludes a small mass near perfect success.

A computational hybrid can transfer either score when it includes
the answer, question and headers and the corresponding test is
efficient. The first test runs the evaluator once on the register.
The second prepares $I/d$ and runs the same evaluator. Computational
indistinguishability controls the two changes in score. The collision
calculation itself applies only within the specified statistical model.

\paragraph{Hidden prefixes with public-suffix puncturing.}
In the true fixed-row experiment the valid prefix $x=X_i$ and the
header determine the inner key as the last $L$ bits of
$a_i\oplus G_i(x)$. Hence $\Gamma=2^L$. Even without the row label,
this prefix leaves at most $m$ possible keys, so
$\Gamma\geq2^L/m$ by Cauchy--Schwarz. A long free suffix can make
the bound in \eqref{eq:collision} small while preserving this key
information. A uniform ambient input has one of the hidden prefixes
with probability $m/2^N$, and public-suffix puncturing can only reduce
the authorized fraction. That fraction remains negligible after
deleting polynomially many full inputs from the ambient sampling
domain. This explains why Theorem~\ref{thm:prf} is compatible with
\eqref{eq:barrier}.

Step~3 of Section~\ref{sec:order} locates the pad comparison in
the mixed-input tests, where no encoding of the seed is needed.

\paragraph{Scope of the score comparison.}
Proposition~\ref{prop:barrier} allows arbitrary secret-dependent
answers and word selection. It bounds a difference in correctness
scores for a specified carrier, evaluator and classical law. It
makes no hardness claim about LWE or arbitrary computationally hidden
quantum states. For this approach, achieving the stated joint scores
on fresh public inputs with immediate evaluation under the same
assumptions remains open.

\section{Relation to prior work and finite verification}\label{sec:context}

\subsection{Functionality, challenge law and assumptions}

Aaronson introduced quantum copy-protection~\cite{Aar09}. To compare
security guarantees, we focus on what the splitter learns before
separation, how the referee samples the two questions and which
evaluators may deviate from the prescribed algorithm.

\paragraph{Points and compute-and-compare programs.}
Broadbent, Jeffery, Lord, Podder and Sundaram~\cite{BJLPS21}
give assumption-free secure software leasing (SSL) for
compute-and-compare circuits. Their point-function copy-protection
step uses an honest--malicious experiment with one honest evaluator.
Theorem~\ref{thm:membership} allows two arbitrary separated evaluators
and scores their simultaneous answers under explicit source conditions.
Coladangelo, Majenz and Poremba~\cite{CMP20} establish nontrivial
security against malicious evaluators for compute-and-compare in the
QROM and a stronger leasing guarantee in that model. Our plain-model
extension uses matched conditional distributions on preimages.

Kitagawa and Nishimaki~\cite[Theorems~5.5--5.6 and
Remark~5.7]{KN23} obtain one-out-of-many security for single-bit
points from LWE. They also state a two-receiver result in which the
target or a single uniform resample goes to both receivers. That
statement requires one-time unclonable-indistinguishable encryption
in place of its one-out-of-many variant. They omit its separate
proof and discuss the extra assumption needed for the proposed
oracle instantiation. At resampling probability $1/2$ this is the
shared question law for a uniform single target.

\paragraph{Multi-point membership.}
Ananth and Behera~\cite[Appendix~A, Corollaries~91--92]{AB24}
treat fixed-size accepting sets and identical challenges via
unclonable puncturable obfuscation (UPO). Their concrete instantiation
uses an additional simultaneous inner product conjecture. Chevalier,
Hermouet and Vu~\cite{CHV24} distinguish the conjectures for product
and identical challenges in their plain-model point construction.

Behera, \c{C}akan and Goyal~\cite[Remark~2 and Corollary~6]{BCG26}
treat identical challenges for $k$-point functions. Their random-member
marginal is the law of a uniform member of a newly sampled set. Their
general corollary assumes post-quantum iO and LWE and requires efficient
sampling, preimage sampling and entropy bounds for the set and a random
member. For sparse uniform sets, post-quantum one-way functions can
replace LWE while iO remains an assumption. Our statistical joint
bound uses the subset collision conditions in \eqref{eq:extraction}
and covers all four laws in Theorem~\ref{thm:membership}. Entropy
bounds for a set and a random member need not imply these conditions.

\paragraph{From independent to coupled questions.}
For equal coin marginals, Ananth, Kaleoglu and Liu~\cite[Lemma~18]{AKL23}
give a bound of the form $6p_{\rm ind}^{1/3}$. Their Corollary~6
transfers evasive cloning guarantees when the induced assumption has
verifiably polynomial image. Section~\ref{sec:scores} also gives
$p_{\rm coupled}\leq\sqrt{p_{\rm ind}}$ for unequal marginals. Both
preserve negligible success. Our word bound uses the coupling directly,
and the signed proof preserves the baseline of $1/2$.

\paragraph{Classical constrained keys.}
Jiaqi Cheng and Rishab Goyal~\cite{ChG26} construct collusion-resistant
constrained PRFs from LWE for compute-and-compare and predicated
range constraints. They also give constraint privacy against collusion
for compute-and-compare. Those guarantees concern combinations of
classical keys. Our $\Exp_{\mathrm{sel}}$ gives one classical key and
reveals the policy. Our quantum experiment protects one hidden-prefix
credential with public-suffix puncturing against splitting.
Compute-and-compare in Theorem~\ref{thm:membership} refers to a
membership test on circuit outputs.

\paragraph{PRF copy-protection and collusion.}
Coladangelo, Liu, Liu and Zhandry~\cite{CLLZ21} protect a non-evasive
PRF in the plain model. They test simultaneous evaluation on two
independent uniform inputs. One of their constructions assumes
post-quantum iO, one-way functions and extractable witness encryption.
Liu, Liu, Qian and Zhandry~\cite{LLQZ22} address bounded collusion,
with the polynomial copy bound fixed in advance. \c{C}akan and
Goyal~\cite{CGcoll} obtain unbounded collusion resistance for PRF
keys under subexponentially secure post-quantum iO and LWE.
In our setting only $\Exp_{\mathrm{master}}$ tests the entire GGM
function. The quantum program implements its hidden-prefix restriction
to $\mathcal A_X$ with public-suffix puncturing. A uniform ambient
input lands there with probability at most $m2^{-N}$. The splitter
receives a single program before any prefix disclosure. The referee
asks both receivers authorized questions and requires both answers
to be correct. Joint success is negligible for superlogarithmic
output lengths. For bits and decisions the baseline is one half
under the conditions of item~3.

\paragraph{Challenge entropy and disclosure.}
Coladangelo and Gunn~\cite{CG23} use quantum state
indistinguishability obfuscation (qsiO) to obtain best-possible
copy-protection and study concrete guarantees for puncturable
programs. Their qsiO construction is relative to a quantum oracle.
Kitagawa and Yamakawa~\cite{KY25} treat PRF protection with entropic
inputs and evaluation queries using polynomially secure iO and
one-way functions. Ananth et al.~\cite{ABHKY26} merge and subsume
that report and the earlier work of Ananth, Behera and Huang~\cite{ABH25}.
Their broader UPO results include constructions from iO and LWE.
Our splitter has no authorized evaluation oracle before separation.

Alper \c{C}akan and Vipul Goyal~\cite[Definitions~4--5 and Corollary~1]{CGmp}
protect malleable-puncturable functionalities under subexponentially
secure iO and one-way functions. Their high min-entropy requirement
concerns the challenge input distribution. Their game runs the challenge
sampler twice at the same challenger state. Malleable puncturing
specifies which inputs are related to a challenge. Our public-suffix
puncturing simply specifies the deleted leaves. Condition A controls
the hidden-prefix source, whereas \eqref{eq:collision} concerns fresh
authorized inputs given $(X,Z)$. A fixed row and allowed suffix
give conditional collision probability one even when A holds. A long uniform
allowed suffix can yield negligible collision probability while the
authorized fraction remains negligible.

\paragraph{PRF leasing.}
Kitagawa, Nishimaki and Yamakawa~\cite[Definition~2.23]{KNY21}
give finite-term PRF leasing from LWE in the common reference string
model. Their average-case test combines acceptance of the returned
software with residual success under the prescribed evaluation
algorithm. Our two separated receivers may run arbitrary efficient
algorithms. There is no return test, and our guarantee concerns the
hidden-prefix restriction with public-suffix puncturing.

\paragraph{Companion work.}
Peng and Wu~\cite{PW27} treat a single target with polynomial
payloads. Moving to a list of distinct inputs requires a joint
analysis of the offsets and the distribution of hits, given in
\eqref{eq:offsets}--\eqref{eq:records}. The January 1, 2027
point-function release has version DOI
\href{https://doi.org/10.5281/zenodo.25859761}{10.5281/zenodo.25859761}.
The DOI
\href{https://doi.org/10.5281/zenodo.25834734}{10.5281/zenodo.25834734}
identifies the public-key unclonable encryption paper~\cite{PW26},
which gives the inner encoding and the common-mask operator
calculation. Here we prove the estimates for distinct marginals,
local signs and function-dependent candidates. We cite these works
for comparison and attribution. We give the security arguments in
full under the stated source conditions and, for the computational
claims, the explicit LWE assumption.

\subsection{Reproducible finite checks}

The accompanying \texttt{verify.py} uses exact integer and rational
arithmetic. The following command runs all thirteen groups of checks
from the release directory.
\begin{center}
\texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py}
\end{center}
The checks cover dimensions and modular differences, controlled-Pauli
isometries, covariance, binary phases, the four Choi scores, orthogonal
cutoffs, Schur complements and projected powers, stream comparisons,
the sampling grid and joint extraction with empty fibers. They also
cover suffix partitions, key uniformity at fixed offsets, mask, shift
and word, local compression, coupled word scores, signed comparisons,
harmonic weighting for six couplings, conditional score gaps and subset
ratios. Finite identities do not certify the asymptotic reductions,
LWE or bounds over all strategies.

The matrix routines and selected encoding, binary, Choi, inverse and
stream checks adapt the verification code of Qian Peng and Peiwei
Wu~\cite{PW27}, originally released under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The release extends the checks to multiple rows, masked credentials,
mean scores, coupled questions and the collision-entropy bound.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}